\documentclass[11pt,reqno]{amsproc}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[a4paper,textwidth=6.2in,textheight=9.15in]{geometry}
\usepackage{microtype,enumitem,booktabs,array}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Quadrics and strong maximal rank},pdfauthor={Bob Smith}}

\makeatletter
\g@addto@macro\@setauthors{\begin{center}\small\@date\end{center}}
\makeatother
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Gr}{Gr}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Bl}{Bl}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbf P}
\renewcommand{\AA}{\mathbf A}
\newcommand{\CC}{\mathbf C}

\newcommand{\calB}{\mathcal B}
\newcommand{\Pol}{\operatorname{Pol}}
\newcommand{\bnd}{\mathsf B}
\title[Quadrics and strong maximal rank]{Quadrics and strong maximal rank}
\author{Bob Smith}
\date{November 27, 2026}
\begin{document}
\begin{abstract}
We prove the quadratic Strong Maximal Rank Conjecture on the injective
side of its original numerical range, including the dimension of every
failure component. The proof combines a bound for the projective
incidence of quadratic relations with a positive Chern intersection.
We also obtain uniform quadratic-kernel bounds and rank estimates
for higher multiplication cokernels.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
We work over \(\CC\). Let \(C\) be a smooth projective connected curve
of genus \(g\), and let \(L\) be a line bundle of degree \(d\).
Put \(V=H^0(C,L)\), \(c=\dim V\), and, for an integer \(m\geq2\),
\[
 \mu_{m,L}\colon\Sym^m V\longrightarrow H^0(C,L^m).
\]
For a very ample \(L\), its kernel is the space of degree-\(m\)
equations of the embedded curve, and its cokernel measures failure
of degree-\(m\) normal generation.
We write
\[
 Q_m(L)=H^0(C,L^m)/\im\mu_{m,L},\qquad b_m(L)=\dim Q_m(L).
\]

The parameter spaces are
\begin{align*}
 W_d^r(C)&=\{L\in\Pic^d(C):h^0(C,L)\geq r+1\},\\
 G_d^r(C)&=\{(L,V):L\in\Pic^d(C),\ V\subseteq H^0(C,L),\ \dim V=r+1\}.
\end{align*}
Brill--Noether theory determines their dimensions on a general curve,
and the Gieseker--Petri theorem gives smoothness of \(G_d^r(C)\)
\cite{ACGH,Gieseker}. Multiplication imposes further determinantal
conditions on these spaces. We use the numerical notation
\[
 r=c-1,\qquad s=g-d+r,\qquad
 \rho=\rho(g,r,d)=g-(r+1)(g-d+r).
\]
The classical maximal-rank problem asks whether a general embedded
curve imposes independent conditions on hypersurfaces of each degree.
Its history includes Severi's work of 1915 and Harris's formulation
in 1982; see the historical discussion in \cite{JP}.
The quadratic case was proved by Ballico \cite{BallicoQuadrics}.
Jensen--Payne \cite{JP} gave a tropical proof using independence of
piecewise-linear functions on chains of loops. Liu--Osserman--Teixidor
i Bigas--Zhang \cite{LOTZMultiplication} developed a proof through
limit linear series on chains of elliptic curves. Larson
\cite{Larson} proved the Maximal Rank Theorem in all degrees.
These statements concern a general linear series on a general curve.

Uniform results for every line bundle have a different history.
Teixidor i Bigas \cite{Teixidor} proved in 2003 that
\(\mu_{2,L}\) is injective for every \(L\) of degree at most \(g+1\)
on a general curve, by degeneration to an elliptic chain.
Ballico \cite{BallicoTF} treated corresponding injectivity statements
for nonfree rank-one sheaves on nodal and cuspidal curves with general
normalization. Farkas \cite[Remark 5.6]{FarkasGaussian} recorded the
bound \(\dim\ker\mu_{2,L}\leq a(a+1)\) when
\(d\leq g+a+1\), for \(a\geq0\).
On the surjective side, Ballico--Fontanari \cite{BF} obtained
normal-generation criteria for every line bundle in explicit ranges
of degree and speciality, using vector-bundle extensions and
Clifford-type estimates.

Aprodu and Farkas proposed the Strong Maximal Rank Conjecture in
their 2008 preprint, published in 2011 as \cite{AF}.
Their formulation arose from the study of syzygetic loci and
effective divisors on moduli spaces of curves. Its original range is
\begin{equation}\label{eq:originalrange}
 s\geq0,\qquad 0\leq\rho<r-2,\qquad m\geq2.
\end{equation}
For a general \(C\), the conjecture predicts that the locus in \(W_d^r(C)\)
where \(\mu_{m,L}\) fails to have maximal rank has dimension
\begin{equation}\label{eq:smrcdimension}
 \rho-1-\left|\binom{r+m}{m}-(md+1-g)\right|,
\end{equation}
with a negative value meaning that the locus is empty.
The numerical restrictions make every series complete and very ample.
Petri injectivity gives \(H^1(L^m)=0\) for \(m\geq2\), so the two
ranks in this formula are the actual source and target dimensions.
The determinantal lower bound applies to each irreducible component;
an upper bound of the displayed size therefore determines every
component. When \(\rho=0\), monodromy reduces the strong statement
to ordinary maximal rank. Aprodu--Farkas also recorded the
nonnegative-dimensional quadratic case \((g,r,d)=(14,5,17)\)
in \cite[Remark 5.6]{AF}.

The later strong results illustrate the role of these dimension
questions in moduli theory. Liu--Osserman--Teixidor i Bigas--Zhang
\cite{LOTZ} and Farkas--Jensen--Payne \cite{FJP2223} proved
quadratic injectivity for every \(L\in W_{g+3}^6(C)\) when
\(g=22,23\). Farkas--Jensen--Payne \cite[Theorem 1.5]{FJP13}
proved quadratic surjectivity for every \(L\in W_{16}^5(C)\)
on a general genus-thirteen curve. Their tropical constructions
also control degeneracy loci over moduli divisors. The resulting
divisor calculations establish general type for
\(\overline{\mathcal M}_{22}\), \(\overline{\mathcal M}_{23}\),
and the Prym moduli space \(\overline{\mathcal R}_{13}\)
\cite{FJP2223,FJP13}.
Here \(\mathcal M_g\) parametrizes smooth curves of genus \(g\),
\(\overline{\mathcal M}_g\) is its stable-curve compactification,
and \(\overline{\mathcal R}_g\) parametrizes stable Prym curves.

Intersection theory supplies a complementary source of results.
Cotterill--Alonso Gonzalo--Zhang \cite{CAGZ} computed virtual
strong-maximal-rank classes, proved positivity in several ranges,
and related these calculations to canonical-determinant
Brill--Noether theory. Their Section~5.2.2 gives the Schur sum
for the injective-side class. Lian's 2026 preprint \cite{Lian}
constructs unobstructed maps from general curves to smooth quadrics.
Its Corollary~4.4.2 gives an expected-dimensional failure component
throughout the nonnegative-dimensional injective band considered
below; Proposition~4.4.1 gives a one-dimensional kernel at the
constructed point. In Section~\ref{sec:haar} we express the
injective-side Schur sum as a centered Haar moment and prove its
positivity. The upper bound below controls the whole relation
incidence and consequently every failure component.

We retain both the line bundle and its projective quadratic equation.

\begin{theorem}\label{thm:q1}
Let \(s,t,\rho\) be integers with \(s\geq2\), \(t\geq3\), let
\(c=s+t\), and set
\[
 g=cs+\rho,\qquad d=g+t-1,\qquad 0\leq\rho\leq c-4.
\]
Put
\[
 K=\binom{t-1}{2},\qquad m_0=\binom{s}{2},\qquad
 \Delta=K-m_0.
\]
For a sufficiently general smooth curve \(C\) of genus \(g\), the
projective relation incidence
\[
 \mathcal R_d^{c-1}(C)=
 \{(L,[q]):L\in W_d^{c-1}(C),\
             0\ne q\in\ker\mu_{2,L}\}
\]
satisfies
\begin{equation}\label{eq:q1main}
 \dim\mathcal R_d^{c-1}(C)\leq\Delta-1.
\end{equation}
A negative upper bound means that the incidence is empty.
For every integer \(\kappa\geq1\),
\begin{equation}\label{eq:q1stratum}
 \dim\{L\in W_d^{c-1}(C):\dim\ker\mu_{2,L}=\kappa\}
       \leq\Delta-\kappa.
\end{equation}
If \(\Delta\geq0\), then \(b_2(L)\leq\rho\) for every such \(L\),
and \(\mu_{m,L}\) is surjective for every \(m\geq3\).
If \(\Delta\leq0\), every \(\mu_{2,L}\) is injective.
\end{theorem}

The proof combines a cuspidal diagonal filtration with an all-order
elliptic residue calculation. It includes nonfree torsion-free limits
and all collisions of the auxiliary divisors.

\begin{corollary}\label{cor:injectivesmrc}
Let \(g\geq2\), \(r,d\) satisfy the original range
\eqref{eq:originalrange}, and suppose
\(\binom{r+2}{2}\leq2d+1-g\). For a sufficiently general curve
\(C\), the quadratic failure locus in \(W_d^r(C)\) is empty
if the number in \eqref{eq:smrcdimension}, with \(m=2\), is negative.
Otherwise every irreducible component has that dimension, and
the general point of every component has a one-dimensional kernel.
The nonnegative case consists exactly of
\[
 r=2s+1,\qquad g=(2s+2)s+\rho,\qquad d=g+s+1,
 \qquad s\leq\rho\leq2s-2,\quad s\geq2.
\]
Its failure locus is nonempty of pure dimension \(s-1\), and
every \(\mu_{m,L}\), \(m\geq3\), is surjective.
\end{corollary}

The proof is given after the intersection calculation in
Section~\ref{sec:haar}. On the strictly surjective side,
Theorem~\ref{thm:q1} instead gives the bounds in
Corollary~\ref{cor:q1consequences}, including
\(\dim\{L:b_2(L)\geq e\}\leq\rho-e\) for \(e\geq1\).

Our second result relates the cokernels for successive powers of one
line bundle.
For an integer \(m\geq3\) and \(\epsilon\in Q_m(L)^*\),
multiplication defines
\begin{equation}\label{eq:contractionintro}
 \delta_\epsilon\colon V\longrightarrow Q_{m-1}(L)^*,
 \qquad \delta_\epsilon(v)([a])=\epsilon(va).
\end{equation}
It is well defined because \(\epsilon\) annihilates products of \(m\)
sections.

\begin{theorem}\label{thm:maincokernel}
Fix \(g\geq2,d,c\), with \(c\geq5\) and
\[
 0\leq \rho=g-c(g-d+c-1)\leq c-2.
\]
On a sufficiently general smooth curve \(C\) of genus \(g\), let \(L\)
be any very ample line bundle of degree \(d\) with \(h^0(L)=c\).
Every nonzero \(\epsilon\in Q_3(L)^*\) satisfies
\(\rk\delta_\epsilon\geq c-2\), and every nonzero
\(\epsilon\in Q_m(L)^*\), \(m\geq4\), satisfies
\(\rk\delta_\epsilon\geq c-1\). Consequently
\begin{align}
 b_3&\leq3\max\{0,b_2-c+3\},\label{eq:maincubic}\\
 b_m&\leq2\max\{0,b_{m-1}-c+2\}\quad(m\geq4).\label{eq:mainhigher}
\end{align}
In particular:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item if \(b_2\leq c-3\), then \(\mu_{m,L}\) is surjective for all \(m\geq3\);
 \item if \(b_2\leq c-2\), then \(b_3\leq3\) and \(\mu_{m,L}\) is
 surjective for all \(m\geq4\).
\end{enumerate}
\end{theorem}

The theorem applies to every line bundle in the original range
\eqref{eq:originalrange} with \(c\geq5\): in that range very ampleness
and completeness follow from Brill--Noether theory and the secant
theorem of Farkas \cite{FarkasSecant}. At the two additional values
\(\rho=c-3,c-2\), very ampleness remains an explicit hypothesis.
The proof uses finite Frobenius quotients to handle arbitrary
nonreduced divisors. Rank-two extensions and the ordinary Petri map
then convert a large contraction kernel into a forbidden divisor.

For an integer \(h\), set
\begin{equation}\label{eq:Bdefinition}
 \bnd(h)=\sum_{j\geq1}\max\{0,2h+1-4j\}
 =\begin{cases}0,&h\leq1,\\ \binom{h}{2},&h\geq2.\end{cases}
\end{equation}
The sum is finite.
\begin{theorem}\label{thm:coarse}
For fixed \(g\geq2,d\geq0\), a sufficiently general smooth curve \(C\)
of genus \(g\) has the following property. For every degree-\(d\)
line bundle \(L\) and every subspace \(V\subseteq H^0(C,L)\),
\begin{equation}\label{eq:coarsekernel}
 \dim\ker\bigl(\Sym^2V\longrightarrow H^0(C,L^2)\bigr)
 \leq\bnd(d-g).
\end{equation}
In particular all these maps are injective when \(d\leq g+1\).
\end{theorem}

The proof keeps torsion-free limits of line bundles. Evaluation
at smooth points specializes relations without requiring
symmetric powers of a nonfree sheaf to commute with specialization.
The central estimate is an explicit diagonal filtration of symmetric
biforms on the normalization of a rational cuspidal curve.

\begin{corollary}\label{cor:numerical}
Let \(s\geq2\), \(t\geq3\), \(c=s+t\), and
\[
 g=cs+\rho,\qquad d=g+t-1,\qquad 0\leq\rho\leq c-4.
\]
For a sufficiently general \(C\), every \(L\in W_d^{c-1}(C)\) has
\(h^0(L)=c\) and satisfies, with \(K=\binom{t-1}{2}\),
\begin{align}
 \max\{0,K-\tbinom{s}{2}-\rho\}
 &\leq\dim\ker\mu_{2,L}\leq K,\label{eq:twosidedkernel}\\
 \max\{0,\tbinom{s}{2}+\rho-K\}
 &\leq b_2(L)\leq\tbinom{s}{2}+\rho.\label{eq:twosidedcokernel}
\end{align}
If \(\binom{s}{2}+\rho\leq c-3\), all \(\mu_{m,L}\), \(m\geq3\),
are surjective. If \(\binom{s}{2}+\rho\leq c-2\), then
\(b_3(L)\leq3\) and all \(\mu_{m,L}\), \(m\geq4\), are surjective.
\end{corollary}

The first alternative covers every original parameter with \(s=2\)
and \(t\geq3\). It also covers \((g,r,d)=(18,5,20)\): the quadratic
target has dimension \(23\), whereas the quadratic source has
dimension \(21\), so quadratic surjectivity is impossible.
The conclusion concerns surjectivity from degree three onward.
For \(s=2\) and \(r\geq9\), normal generation in the original
range is already supplied by \cite[Theorem 3]{BF}. The contraction
estimates also apply when the quadratic cokernel is positive, as in
the genus-eighteen example.

The later sections describe subline bundles of canonical extensions
associated with \(Q_2(L)^*\), and compute the rank-three incidence,
retaining the fixed divisor of its three-dimensional support.
The underlying square-pencil description is classical; compare
Park \cite{Park}. Retaining the support divisor corrects the
odd-degree emptiness assertion in \cite[v1, Theorem 3.2]{Robu}.
An appendix determines the scheme structure of an explicit Robin
rank-drop locus, including its exceptional support lines.

\section{General-curve inputs and notation}
The notation \(\PP(E)\) parametrizes lines in \(E\),
and \(\Gr(k,E)\) parametrizes its \(k\)-dimensional subspaces.
For \(V\subseteq H^0(C,L)\), write
\(\mu_{m,V}:\Sym^mV\to H^0(C,L^m)\) for multiplication on that
subspace. An effective divisor may be nonreduced. For \(D\geq0\), put
\[
 q_L(D)=\rk\bigl(H^0(L)\longrightarrow H^0(L|_D)\bigr),
 \qquad \ell(D)=\deg D.
\]
For fixed numerical data, \emph{general curve} means a curve in a
nonempty Zariski open subset of \(\mathcal M_g\).
Only finitely many divisor lengths and ranks occur in the secant
arguments, so a single open subset suffices for every \(L,D\) considered.

Write \(K_C\) for the canonical bundle. We use the
Brill--Noether and Gieseker--Petri theorems
\cite{ACGH,Gieseker}. Thus \(G_d^r(C)\), when nonempty on a general
curve, is smooth of dimension \(\rho(g,r,d)\), and for every \(A\),
\begin{equation}\label{eq:petri}
 H^0(A)\otimes H^0(K_CA^{-1})\longrightarrow H^0(K_C)
\end{equation}
is injective. The third input is the following form of
\cite[Theorem 0.1 and the incidence estimate preceding
Corollary 0.2]{FarkasSecant}.

\begin{theorem}[Farkas's secant estimate]\label{thm:secant}
Let \(c=r+1\), \(1\leq q\leq r\), and \(\ell>q\).
For a general \(C\), the incidence of
\((D,(L,V))\in C^{(\ell)}\times G_d^r(C)\) with
\(\rk(V\to H^0(L|_D))\leq q\) has dimension at most
\begin{equation}\label{eq:secantbound}
 \rho-(\ell-q)(c-q)+\ell.
\end{equation}
If this number is negative, the incidence is empty.
\end{theorem}
The substitution in the cited theorem is \(e=\ell\), \(f=\ell-q\).
Its condition \(r-e+f\geq0\) becomes \(q\leq r\).
This upper-bound theorem has no restriction \(\ell\leq g\).
The full symmetric product includes all multiplicity partitions.
Write
\begin{equation}\label{eq:Fpenalty}
 F_c(\ell,q)=(\ell-q)(c-q)-\ell
             =\ell(c-q-1)-q(c-q).
\end{equation}

\begin{lemma}\label{lem:petricohomology}
On a Petri curve, if \(h^0(L)\geq2\), then
\(H^0(K_CL^{-2})=0\) and \(H^1(L^a)=0\) for every \(a\geq2\).
More generally, if \(h^0(L)=c\geq2\) and \(D\geq0\) has
\(\deg D\leq c-2\), then
\begin{equation}\label{eq:petrijets}
 H^1(L^2(-D))=0.
\end{equation}
In particular \(L^2\) separates every subscheme of length
at most \(c-2\); for \(c\geq3\) it is \((c-3)\)-very ample.
\end{lemma}
\begin{proof}
If \(u\in H^0(K_CL^{-2})\) is nonzero and \(v,w\in H^0(L)\)
are independent, then
\(v\otimes uw-w\otimes uv\)
is a nonzero Petri-kernel tensor. Its nonzeroness follows because
multiplication by a nonzero section on an integral curve is injective.
This contradicts \eqref{eq:petri}. For \(a>2\), multiplication by a
nonzero section of \(L^{a-2}\) injects \(H^0(K_CL^{-a})\) into
\(H^0(K_CL^{-2})\). Apply Serre duality.
For the stronger assertion, \(h^0(L(-D))\geq c-\deg D\geq2\).
If \(0\ne u\in H^0(K_CL^{-2}(D))\), choose independent
\(v,w\in H^0(L(-D))\). Their zeros cancel the allowed poles
of \(u\), so \(uv,uw\in H^0(K_CL^{-1})\), and the same
nonzero Petri tensor \(v\otimes uw-w\otimes uv\) gives a
contradiction. Serre duality proves \eqref{eq:petrijets}.
The exact sequence for restriction to \(D\) then proves
surjectivity of \(H^0(L^2)\to H^0(L^2|_D)\).
\end{proof}

For a line bundle \(L\), put \(V=H^0(L)\). For \(p\geq0\),
the Koszul group \(K_{p,3}(C,L)\) is the middle cohomology of
\[
 \bigwedge^{p+1}V\otimes H^0(L^2)
 \longrightarrow \bigwedge^pV\otimes H^0(L^3)
 \longrightarrow \bigwedge^{p-1}V\otimes H^0(L^4),
\]
where the last term is zero for \(p=0\). The arrows are given by
\[
 (v_1\wedge\cdots\wedge v_a)\otimes s
 \longmapsto
 \sum_{i=1}^a(-1)^{i-1}
 (v_1\wedge\cdots\wedge\widehat{v_i}\wedge\cdots\wedge v_a)
       \otimes(v_i s).
\]

\begin{proposition}[The Petri tail of the section ring]\label{prop:petritail}
Let \(L\) be a globally generated line bundle on a Petri curve,
and put \(V=H^0(L)\), \(c=\dim V\geq3\). For the complete section
ring \(R(L)=\bigoplus_{a\geq0}H^0(L^a)\), one has
\[
 K_{p,3}(C,L)=0\qquad(0\leq p\leq c-3),
 \qquad \dim K_{c-2,3}(C,L)=h^1(L).
\]
In particular, multiplication
\[
 V\otimes H^0(L^{a-1})\longrightarrow H^0(L^a)
\]
is surjective for every \(a\geq3\). Thus the defect module
\(\bigoplus_{a\geq2}Q_a(L)\), with its natural
\(\Sym V\)-module structure, is generated by \(Q_2(L)\).
\end{proposition}

\begin{proof}
Let
\[
 0\longrightarrow M_L\longrightarrow V\otimes\OO_C
       \longrightarrow L\longrightarrow0
\]
be the evaluation sequence. The second Koszul differential has
kernel \(H^0(\bigwedge^pM_L\otimes L^3)\), by a local splitting
of this sequence. Taking exterior powers and tensoring gives
\[
 0\longrightarrow\bigwedge^{p+1}M_L\otimes L^2
 \longrightarrow\bigwedge^{p+1}V\otimes L^2
 \longrightarrow\bigwedge^pM_L\otimes L^3\longrightarrow0.
\]
Since \(H^1(L^2)=0\) by Lemma~\ref{lem:petricohomology},
\[
 K_{p,3}(C,L)\simeq
 H^1(\bigwedge^{p+1}M_L\otimes L^2).
\]
The bundle \(M_L\) has rank \(c-1\) and determinant
\((\det V)\otimes L^{-1}\). Serre duality therefore identifies
the dual of this group, up to the constant one-dimensional factor
\((\det V)^*\), with
\[
 H^0\bigl(\bigwedge^{c-2-p}M_L\otimes K_CL^{-1}\bigr).
\]
Put \(k=c-2-p\). If \(k\geq1\), this is the kernel of
\[
 \bigwedge^k V\otimes H^0(K_CL^{-1})
 \longrightarrow\bigwedge^{k-1}V\otimes H^0(K_C).
\]
The arrow factors through exterior comultiplication
\(\bigwedge^k V\to\bigwedge^{k-1}V\otimes V\), followed by
the Petri map. Exterior multiplication composed with the first
map is \(k\) times the identity, up to a fixed sign; hence that
map is injective in characteristic zero. The Petri map is
injective as well, so the displayed kernel vanishes. If \(k=0\),
the space is \(H^0(K_CL^{-1})\). This proves both Koszul assertions.

The assertion for \(a=3\) is exactly \(K_{0,3}=0\).
Choose a two-dimensional generating subspace \(V_0\subseteq V\):
two general sections have no common zero on a curve. For \(a\geq4\),
its evaluation sequence, tensored with \(L^{a-1}\), is
\[
 0\longrightarrow L^{a-2}\longrightarrow V_0\otimes L^{a-1}
 \longrightarrow L^a\longrightarrow0.
\]
Lemma~\ref{lem:petricohomology} gives \(H^1(L^{a-2})=0\),
which proves surjectivity. Passing to the quotients by products
of degree-one sections yields \(VQ_{a-1}=Q_a\).
\end{proof}

\begin{remark}
The complete section ring and the homogeneous coordinate ring
have different degree-two pieces when \(Q_2(L)\ne0\).
The action \(V\otimes Q_2(L)\to Q_3(L)\) is surjective by
Proposition~\ref{prop:petritail}. The contraction estimates below
bound its target. The Koszul vanishing is a direct
consequence of the classical Petri theorem.
\end{remark}

\begin{lemma}\label{lem:complete}
Suppose \(0\leq\rho=g-c(g-d+c-1)\leq c-2\). On a general curve,
every \(L\in W_d^{c-1}(C)\) has exactly \(c\) sections.
If \(\rho\leq c-4\), every such \(L\) is very ample.
\end{lemma}
\begin{proof}
Put \(s_0=g-d+c-1\). If \(s_0<0\), then
\(\rho=g-cs_0\geq g+c>c-2\), a contradiction. A line bundle with
at least \(c+1\) sections would belong to \(W_d^c(C)\), but
\(\rho(g,c,d)=\rho-c-s_0-1<0\).
The Brill--Noether theorem excludes it. Very ampleness follows from
\cite[Corollary 0.4]{FarkasSecant} with divisor length two, since
\(\rho+2-r=\rho-c+3<0\).
\end{proof}

\section{Finite algebras and interpolation on divisors}
\begin{definition}
A functional \(\lambda\colon A\to\CC\) on a nonzero finite-dimensional
commutative unital algebra is \emph{faithful} if
\((a,b)\mapsto\lambda(ab)\) is nondegenerate.
For \(1\in W\subseteq A\), \(W^m\) denotes the linear span of all
products of \(m\) elements of \(W\).
\end{definition}

\begin{lemma}\label{lem:faithfulquotient}
For a nonzero functional \(\lambda\) on a finite-dimensional
commutative unital algebra \(R\), the subspace
\[
 I_\lambda=\{a\in R:\lambda(ab)=0\text{ for all }b\in R\}
\]
is an ideal, and \(\lambda\) induces a faithful functional on
\(R/I_\lambda\). If \(R=H^0(\OO_D)\) for a divisor on a smooth curve,
then \(R/I_\lambda=H^0(\OO_{D'})\) for a unique nonempty
subdivisor \(D'\leq D\).
\end{lemma}
\begin{proof}
Associativity gives \(\lambda((xa)b)=\lambda(a(xb))=0\) for
\(a\in I_\lambda\), \(x,b\in R\). Thus it is an ideal.
Taking \(b=1\) shows \(I_\lambda\subseteq\ker\lambda\); the induced
pairing has zero radical by construction. The quotient is nonzero.
Locally the ring of a divisor of length \(e\) is
\(\CC[z]/(z^e)\); every quotient by an ideal is
\(\CC[z]/(z^a)\), \(0\leq a\leq e\).
Taking the product over the support proves the last assertion.
\end{proof}

\begin{lemma}[Length bound]\label{lem:length}
Let \(A\) be a nonzero finite-dimensional commutative unital algebra
with a faithful functional \(\lambda\), and let
\(W\subseteq A\) contain \(1\), generate \(A\), and have dimension \(q\).
If \(m\geq2\) is an integer and \(\lambda(W^m)=0\), then \(q\geq2\) and
\begin{equation}\label{eq:length}
 \dim A\geq2q+m-2.
\end{equation}
\end{lemma}
\begin{proof}
Since \(1\in W\), \(W^i\subseteq W^{i+1}\).
If equality holds for some \(1\leq i<m\), the space \(W^i\) is
stable under \(W\), hence under \(A\). It contains \(1\), so equals
\(A\). Then \(W^m=A\), contradicting \(\lambda\ne0\).
All these inclusions are strict, and
\(\dim W^{m-1}\geq q+m-2\).
The spaces \(W\) and \(W^{m-1}\) are orthogonal for the perfect
pairing, giving \eqref{eq:length}.
If \(q=1\), generation implies \(A=W=\CC1\), where
\(\lambda(1)=0\) is incompatible with faithfulness.
\end{proof}

\begin{example}\label{ex:sharp}
For every \(m\geq2\), equality occurs for
\[
 A=\CC[z]/(z^{m+2}),\quad W=\langle1,z\rangle,\quad
 \lambda\Bigl(\sum_{i=0}^{m+1}a_iz^i\Bigr)=a_{m+1}.
\]
The pairing matrix in \(1,z,\ldots,z^{m+1}\) has entry \(1\)
exactly when the indices sum to \(m+1\), and entry \(0\) otherwise.
Its determinant is \((-1)^{(m+2)(m+1)/2}\): the only nonzero term
is the reversal permutation. Thus \(\lambda\) is faithful.
Products in \(W^m\) have degree at most \(m\), so \(\lambda(W^m)=0\).
\end{example}

\begin{lemma}\label{lem:algebrageneration}
If \(L\) is very ample, choose \(v_0\in H^0(L)\) nonvanishing on
the support of an effective divisor \(D\).
After trivializing \(L|_D\) by \(v_0\), the image of \(H^0(L)\)
contains \(1\) and generates \(H^0(\OO_D)\).
The assertion also holds on every subdivisor.
\end{lemma}
\begin{proof}
The embedding defined by \(L\), on the affine patch \(v_0\ne0\),
has coordinate ring generated by the ratios \(v/v_0\).
The ring of the closed finite subscheme \(D\) is a quotient of
this ring. Restriction gives the required generators.
\end{proof}

\begin{lemma}[Hopf's inequality]\label{lem:hopf}
Let \(U,W\) be nonzero finite-dimensional vector spaces. If a bilinear map
\(U\times W\to T\) has no zero product of two
nonzero vectors, its image spans a space of dimension at least
\(\dim U+\dim W-1\).
\end{lemma}
\begin{proof}
Replace \(T\) by the linear span of the image.
If the kernel of \(U\otimes W\to T\)
is zero, the assertion is immediate. Otherwise its projectivization
is disjoint from the Segre variety in \(\PP(U\otimes W)\).
Writing \(a=\dim U,b=\dim W\), the projective dimension theorem gives
\[
 (ab-\dim T-1)+(a+b-2)<ab-1,
\]
which is equivalent to the claimed integer inequality.
\end{proof}

\begin{proposition}[Cubic interpolation]\label{prop:cubicinterpolation}
Under the hypotheses of Theorem~\ref{thm:maincokernel}, if \(D\geq0\)
and \(h^0(L(-D))\geq3\), then
\(\Sym^3H^0(L)\to H^0(L^3|_D)\) is surjective.
\end{proposition}
\begin{proof}
Suppose otherwise. Trivialize by a section nonvanishing on the support.
A nonzero functional annihilating products gives a faithful quotient
\(A=H^0(\OO_{D'})\), \(\varnothing\ne D'\leq D\).
Let \(W\) be the image of \(H^0(L)\), \(q=\dim W\), and
\(\ell=\deg D'\). The preceding lemmas give
\[
 2\leq q\leq c-3,\qquad\ell\geq2q+1.
\]
The penalty \(F_c(\ell,q)\) is increasing in \(\ell\), and hence
\[
 F_c(\ell,q)\geq q(c-q-2)+(c-q-1).
\]
This concave quadratic has endpoint values \(3c-11\) and \(c-1\)
on \([2,c-3]\). The former exceeds the latter by \(2(c-5)\geq0\).
Thus \(F_c(\ell,q)\geq c-1>\rho\), contradicting the secant theorem.
Its conditions hold: \(\ell>q\), \(q\leq r\), and
\(f=\ell-q<\ell\). All these divisor lengths are at most \(d\),
because \(L(-D)\) has a nonzero section.
\end{proof}

\begin{proposition}[Quartic interpolation]\label{prop:quarticinterpolation}
Under the same hypotheses, if \(D\geq0\) and \(h^0(L(-D))\geq2\), then
\(\Sym^mH^0(L)\to H^0(L^m|_D)\) is surjective for every \(m\geq4\).
\end{proposition}
\begin{proof}
Suppose quartic interpolation fails and take a faithful quotient
\((A,W,\lambda)\) with \(\lambda(W^4)=0\).
If \(q=\dim W\leq c-3\), cubic interpolation gives \(W^3=A\),
hence \(W^4=A\), a contradiction. Thus \(q=c-2\geq3\).

If \(v,w\in W\) are nonzero and \(vw=0\), faithfulness makes
\(\lambda_v(a)=\lambda(va)\) nonzero.
Its faithful quotient kills \(w\), so the image of \(W\) has
dimension at most \(c-3\). But
\(\lambda_v(W^3)=\lambda(vW^3)=0\), contradicting cubic
interpolation on the associated subdivisor.
Multiplication on \(W\times W\) therefore has no nonzero zero product.
Hopf's inequality gives \(\dim W^2\geq2q-1\).
As \(\lambda(W^4)=0\), \(W^2\) is totally isotropic, and
\(\ell=\dim A\geq4q-2\).
Since \(c-q=2\),
\[
 F_c(\ell,q)=\ell-2q\geq2q-2>q\geq\rho,
\]
again impossible. The strict inequality uses \(q\geq3\).
Multiplication by a section nonvanishing on \(D\) propagates
quartic interpolation to all \(m\geq4\).
\end{proof}

\section{Contraction ranks and higher cokernels}

\begin{lemma}[Support of an extension class]\label{lem:supportextension}
Let \(m\geq3\) and \(0\ne\epsilon\in Q_m(L)^*\). By Serre duality
it defines an extension
\begin{equation}\label{eq:extension}
 0\longrightarrow K_CL^{1-m}\longrightarrow E_\epsilon
 \longrightarrow L\longrightarrow0.
\end{equation}
Suppose a line subbundle \(A\subseteq E_\epsilon\) maps nontrivially
to \(L\), with image \(A=L(-D)\).
If \(\Sym^mH^0(L)\to H^0(L^m|_D)\) is surjective, then
\(\epsilon=0\), a contradiction.
\end{lemma}
\begin{proof}
The pullback of \eqref{eq:extension} to \(A\) splits, because its
inclusion into \(E_\epsilon\) lifts \(A\to L\).
The image of \(\epsilon\) in \(H^1(K_CL^{-m}(D))\) is therefore zero.
By Serre duality, \(\epsilon\) annihilates \(H^0(L^m(-D))\).
It defines a functional on the image of restriction to \(H^0(L^m|_D)\).
Extend that functional to the whole finite-dimensional target.
Its value on all restricted products is zero.
Surjectivity forces this functional, and hence \(\epsilon\), to be zero.
\end{proof}

\begin{proposition}\label{prop:contractionranks}
Under the hypotheses of Theorem~\ref{thm:maincokernel}, every
nonzero \(\epsilon\in Q_m(L)^*\) satisfies
\[
 \rk\delta_\epsilon\geq
 \begin{cases}c-2,&m=3,\\c-1,&m\geq4.\end{cases}
\]
\end{proposition}
\begin{proof}
Lemma \ref{lem:petricohomology} gives \(H^0(K_CL^{1-m})=0\).
The connecting homomorphism of \eqref{eq:extension} sends \(v\) to
\((a\mapsto\epsilon(va))\in H^0(L^{m-1})^*\).
It lands in \(Q_{m-1}(L)^*\), so it is \(\delta_\epsilon\), and
\begin{equation}\label{eq:h0extension}
 h^0(E_\epsilon)=c-\rk\delta_\epsilon.
\end{equation}
For \(m=3\), suppose \(f_1,f_2,f_3\) are independent sections of
\(E_\epsilon\). Their images \(v_i\) in \(H^0(L)\) are independent.
Put \(a_{ij}=f_i\wedge f_j\in H^0(K_CL^{-1})\).
The rank-two determinant identity gives
\[
 v_1a_{23}-v_2a_{13}+v_3a_{12}=0\quad\text{in }H^0(K_C).
\]
Petri injectivity implies \(a_{12}=a_{13}=a_{23}=0\).
The sections generate a rank-one subsheaf. Its saturation is a line
subbundle \(A\) with at least three sections; its map to \(L\) is nonzero,
since \(H^0(K_CL^{-2})=0\).
Write \(A=L(-D)\). Cubic interpolation and Lemma
\ref{lem:supportextension} give a contradiction.
Thus \(h^0(E_\epsilon)\leq2\).

For \(m\geq4\), the determinant is \(K_CL^{2-m}\), with no sections.
Any two independent sections of \(E_\epsilon\) therefore have zero
wedge and generate a rank-one subsheaf whose saturation is a line
subbundle with at least two sections.
Quartic interpolation, its higher-degree propagation, and Lemma
\ref{lem:supportextension} exclude this.
Hence \(h^0(E_\epsilon)\leq1\). Equation \eqref{eq:h0extension}
proves both assertions.
\end{proof}

\begin{lemma}[Linear spaces of matrices]\label{lem:matrixspace}
Let \(U,W\) be finite-dimensional vector spaces, let \(k\geq0\)
be an integer, and let
\(S\subseteq\Hom(U,W)\) be a linear space whose nonzero elements
have rank at least \(k+1\).
If \(k<\min(\dim U,\dim W)\), then
\[
 \dim S\leq(\dim U-k)(\dim W-k).
\]
If \(\dim W<k+1\), then \(S=0\).
\end{lemma}
\begin{proof}
Put \(a=\dim U,b=\dim W\).
For \(k=0\), the bound is \(\dim S\leq ab\), which follows
from \(S\subseteq\Hom(U,W)\). For the remaining case of the first assertion, assume
\(1\leq k<\min(a,b)\). Matrices of rank at most \(k\) have dimension \(k(a+b-k)\):
choose a \(k\)-dimensional image in \(W\), contributing \(k(b-k)\),
then a surjection \(U\to\CC^k\), contributing \(ak\).
The rank-\(k\) stratum is dense in this determinantal variety.
Its codimension is \((a-k)(b-k)\).
The projective space \(\PP(S)\) is disjoint from its
projectivization. The projective dimension theorem gives the bound.
The last assertion is immediate.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:maincokernel}]
The linear map
\[
 Q_m(L)^*\longrightarrow\Hom(V,Q_{m-1}(L)^*),
 \qquad\epsilon\longmapsto\delta_\epsilon
\]
is injective by Proposition \ref{prop:contractionranks}.
For \(m=3\), apply Lemma \ref{lem:matrixspace} with
\(a=c,b=b_2,k=c-3\). When \(b_2<c-2\), the lemma makes
the image of the displayed injection zero, so \(Q_3(L)^*=0\).
This proves \eqref{eq:maincubic}.
For \(m\geq4\), use \(a=c,b=b_{m-1},k=c-2\), proving
\eqref{eq:mainhigher}.
If \(b_2\leq c-3\), then \(b_3=0\), and induction gives all
subsequent vanishings.
If \(b_2\leq c-2\), then \(b_3\leq3<c-1\), since \(c\geq5\).
The higher inequality gives \(b_4=0\) and then all later vanishings.
\end{proof}

\begin{remark}\label{rem:propagation}
A basepoint-free pencil \(P\subseteq H^0(L)\) gives
\[
 0\longrightarrow L^{m-2}\longrightarrow P\otimes L^{m-1}
 \longrightarrow L^m\longrightarrow0.
\]
For \(m\geq4\), \(H^1(L^{m-2})=0\), so
\(P\otimes H^0(L^{m-1})\to H^0(L^m)\) is surjective.
This independently verifies propagation of surjectivity from
degree three, or any later degree.
\end{remark}

\begin{corollary}[Failure strata]\label{cor:strata}
On the very ample locus for Theorem \ref{thm:maincokernel}'s
parameters, let \(\calB_m(e)=\{L:b_m(L)\geq e\}\), \(e\geq1\).
Then
\begin{align*}
 \calB_3(e)&\subseteq
 \calB_2\bigl(c-3+\lceil e/3\rceil\bigr),\\
 \calB_m(e)&\subseteq
 \calB_{m-1}\bigl(c-2+\lceil e/2\rceil\bigr)\quad(m\geq4).
\end{align*}
The dimensions satisfy the resulting inequalities.
\end{corollary}
\begin{proof}
Rearrange \eqref{eq:maincubic} and \eqref{eq:mainhigher}, using
the fact that cokernel dimensions are integers.
\end{proof}

\begin{proposition}[Degree-dependent bounds]\label{prop:generaldegree}
Let \(C\) be general and \(L\) very ample, with
\(d=\deg L\), \(c=h^0(L)\geq5\), and
\(\rho=g-c(g-d+c-1)\).
For \(m\geq3\), \(\rho\leq c+2m-8\) implies
\(\rk\delta_\epsilon\geq c-2\) for every nonzero
\(\epsilon\in Q_m(L)^*\).
For \(m\geq4\), \(\rho\leq m-3\) implies
\(\rk\delta_\epsilon\geq c-1\).
\end{proposition}
\begin{proof}
Failure of the first bound gives a subline with three sections:
use Petri for \(m=3\), and determinant vanishing for \(m\geq4\).
If interpolation fails on its divisor, a faithful quotient has
\(2\leq q\leq c-3\), \(\ell\geq2q+m-2\), and
\[
 F_c(\ell,q)\geq q(c-q-2)+(m-2)(c-q-1).
\]
The endpoint values of this concave quadratic are \(m(c-3)-2\)
and \(c+2m-7\). Their difference is \((m-1)(c-5)\geq0\);
the minimum exceeds \(\rho\).
For the second bound a two-section subline gives
\(2\leq q\leq c-2\). The minimum is now \(m-2\), at \(q=c-2\);
the other endpoint is larger by \(m(c-4)\).
The secant theorem excludes both possibilities.
\end{proof}

\section{A uniform quadratic bound by cuspidal degeneration}

\subsection{The central curve and its torsion-free sheaves}
Choose distinct points \(a_1,\ldots,a_g\) in \(\AA^1\subseteq\PP^1\).
Let \(X\) be the curve with normalization \(\nu\colon\PP^1\to X\)
obtained by replacing the local ring at \(a_i\) by
\(\CC+\mathfrak m_{a_i}^2\).
Writing \(\tau_i=z-a_i\), its completed local ring there is
\(\CC[[\tau_i^2,\tau_i^3]]\), an ordinary cusp.
For example, on the affine chart its coordinate ring is
\[
 \{f\in\CC[z]:f'(a_i)=0\text{ for all }i\}.
\]
It contains \(\prod_i(z-a_i)^2\CC[z]\), so the normalization is
finite. Adding the unchanged point at infinity gives a projective
integral curve. The normalization sequence has a quotient of length
one at each cusp, and hence \(p_a(X)=g\).

\begin{lemma}\label{lem:tfclassification}
Every rank-one torsion-free sheaf \(F\) on \(X\) has the form
\(\nu_J{}_*\!M\), where \(\nu_J\colon X_J\to X\) is the partial
normalization at the cusps where \(F\) is not locally free and
\(M\) is a line bundle on \(X_J\).
If \(b=|J|\) and \(\deg F=d\), then
\[
 p_a(X_J)=g-b,\qquad \deg M=d-b,\qquad H^0(F)=H^0(M).
\]
\end{lemma}
\begin{proof}
Consider a completed cusp ring \(A=\CC[[z^2,z^3]]\), with
normalization \(B=\CC[[z]]\).
A rank-one torsion-free module is a fractional ideal.
Choose a nonzero element of least valuation, divide by it, and
obtain an isomorphic fractional ideal \(I\) with
\(A\subseteq I\subseteq B\). Since \(\dim_\CC(B/A)=1\), it is
either \(A\) or \(B\). Thus the only two local module types are
the free module and the normalization module.
Completion is faithfully flat. At a nonfree cusp the action of
the normalization ring is recovered as the endomorphism ring of
the module; these actions glue to the partial normalization.
The resulting module is locally invertible on \(X_J\), giving \(M\).
Finite pushforward preserves cohomology and Euler characteristic.
Using \(\deg F=\chi(F)-\chi(\OO_X)\) gives
\(\deg F=\deg M+b\), and proves the displayed formulas.
\end{proof}

For such a sheaf, set \(g'=g-b,d'=d-b\).
The pullback of \(M\) to \(\PP^1\) is \(\OO_{\PP^1}(d')\).
In the polynomial trivialization away from infinity, invertibility
at each remaining cusp is a unit multiple of its local cusp ring.
After rescaling, the unit is
\(1+\lambda_i(z-a_i)\) modulo \((z-a_i)^2\).
Consequently, for suitable \(\lambda_i\in\CC\),
\begin{equation}\label{eq:Robinsections}
 H^0(X_J,M)=
 \{f\in\Pol_{d'}:f'(a_i)=\lambda_i f(a_i),\ i\notin J\}.
\end{equation}
Here \(\Pol_e\) means polynomials of degree at most \(e\), and is
zero when \(e<0\). No generality of the \(a_i\) or \(\lambda_i\)
is needed below.

\begin{lemma}[Wronskian bound]\label{lem:wronskian}
Let \(k\geq1\). If a \(k\)-dimensional subspace of \(\Pol_{d'}\) satisfies the
\(g'\) conditions in \eqref{eq:Robinsections}, then
\[
 g'-k(g'-d'+k-1)\geq0.
\]
\end{lemma}
\begin{proof}
At a cusp, if the subspace has a section not vanishing there, its
vanishing sequence is at least \(0,2,3,\ldots,k\).
If every section vanishes there, every derivative does too, and
the vanishing sequence is at least \(2,3,\ldots,k+1\).
In both cases the Wronskian has order at least \(k-1\).
The Wronskian of \(k\) independent sections of \(\OO_{\PP^1}(d')\)
is nonzero in characteristic zero and has total zero degree
\(k(d'-k+1)\). Therefore
\(g'(k-1)\leq k(d'-k+1)\), which is the stated inequality.
\end{proof}

For the parameters \(g=cs+\rho,d=g+c-s-1\), this also proves
that a torsion-free \(F\) with \(h^0(F)\geq c\) can be nonfree
at at most \(\rho\) cusps. If \(\rho<c+s+1\), it has exactly
\(c\) sections: the bound for \(k=c+1\) would read
\(\rho-b-c-s-1\geq0\).
These facts describe the boundary, but completeness is unnecessary
for the quadratic estimate itself.

\subsection{Diagonal filtration of the relation space}

\begin{proposition}\label{prop:centralquadratic}
For \(M\) as in \eqref{eq:Robinsections} and any subspace
\(V\subseteq H^0(M)\),
\[
 \dim\ker\bigl(\Sym^2V\longrightarrow H^0(M^2)\bigr)
 \leq\bnd(d'-g').
\]
\end{proposition}
\begin{proof}
The assertion is immediate when \(d'<0\).
Identify \(\Sym^2V\) with symmetric biforms \(T(x,y)\) of
bidegree at most \(d'\). Its multiplication kernel \(I\) consists
of those with \(T(z,z)=0\).
Let
\[
 I_j=\{T\in I:(x-y)^{2j}\text{ divides }T\},\qquad j\geq1.
\]
Symmetry shows \(I=I_1\).
For \(T=(x-y)^{2j}R\in I_j\), \(R\) is symmetric and has
bidegree at most \(d'-2j\). Define
\(\gamma_j(T)(z)=R(z,z)\).
Its kernel on \(I_j\) is \(I_{j+1}\): if \(R\) vanishes on
the diagonal, its quotient by \(x-y\) is alternating and also
vanishes on the diagonal, so \((x-y)^2\) divides \(R\).

Every element of \(V\) obeys the Robin condition. Applying it
in the \(x\) variable to \(T\), and dividing by
\((a_i-y)^{2j-1}\), gives the polynomial identity
\begin{equation}\label{eq:RobinR}
 2jR(a_i,y)+(a_i-y)\bigl(R_x(a_i,y)-\lambda_iR(a_i,y)\bigr)=0.
\end{equation}
At \(y=a_i\), it gives \(R(a_i,a_i)=0\).
Its derivative with respect to \(y\), evaluated there, gives
\[
 2jR_y(a_i,a_i)-R_x(a_i,a_i)=0.
\]
Symmetry identifies the two partial derivatives, so
\((2j-1)R_x(a_i,a_i)=0\).
Thus \(\gamma_j(T)\) vanishes to order at least two at every
remaining cusp.

Put \(P(z)=\prod_{i\notin J}(z-a_i)\). We have proved an injection
\[
 I_j/I_{j+1}\hookrightarrow
 P(z)^2\Pol_{\,2d'-4j-2g'}.
\]
Therefore
\[
 \dim I\leq\sum_{j\geq1}\max\{0,2(d'-g')+1-4j\}
          =\bnd(d'-g').
\]
The filtration terminates by the bidegree bound.
\end{proof}

The sum in \eqref{eq:Bdefinition} is evaluated as follows.
If \(h=2a\geq2\), its nonzero terms are
\(4a-3,4a-7,\ldots,1\), whose sum is \(a(2a-1)\).
If \(h=2a+1\geq3\), its terms are
\(4a-1,4a-5,\ldots,3\), with sum \(a(2a+1)\).
These are respectively \(\binom{2a}{2}\) and
\(\binom{2a+1}{2}\); for \(h\leq1\) there is no positive term.

\subsection{A framed projective deformation}
The following construction fixes the outside coordinate and every
overlap map used in the residue calculation.

\begin{lemma}\label{lem:framedplumbing}
For the cuspidal curve \(X\) above, put
\[
 S=\CC[[\alpha_1,\beta_1,\ldots,\alpha_g,\beta_g]],\qquad
 \mathfrak m=(\alpha_i,\beta_i)_{i=1}^g,\qquad
 U=\PP^1\setminus\{a_1,\ldots,a_g\}.
\]
There is a flat projective family \(\mathcal X\to\Spec S\)
with geometrically integral, locally planar fibres and special fibre \(X\).
On every finite \(\mathfrak m\)-adic thickening its outside chart
is the constant chart \(U\), and its cusp charts have equations
\[
 y_i^2=x_i^3+\alpha_i x_i+\beta_i.
\]
Writing \(\tau_i=z-a_i\), the overlap maps are
\begin{equation}\label{eq:framedoverlap}
 x_i=\tau_i^2,\qquad
 y_i=\tau_i^3
 \left(1+\frac{\alpha_i}{\tau_i^4}
          +\frac{\beta_i}{\tau_i^6}\right)^{1/2}.
\end{equation}
Every fixed point of \(U\), including infinity, lifts to a smooth
section. For arbitrary constants \(A_i,B_i\), the substitution
\(\alpha_i=A_i u^4\), \(\beta_i=B_i u^6\) defines a projective
one-parameter family. If \(4A_i^3+27B_i^2\ne0\) for all \(i\),
its geometric generic fibre is smooth.
\end{lemma}

\begin{proof}
Set \(S_n=S/\mathfrak m^{n+1}\) and
\(U_n=U\times\Spec S_n\). For each \(i\), define
\[
 h_i(x)=\prod_{j\ne i}\bigl(x-(a_j-a_i)^2\bigr),\qquad
 Y_{i,n}=\Spec
 \frac{S_n[x_i,y_i,h_i(x_i)^{-1}]}
 {y_i^2-x_i^3-\alpha_i x_i-\beta_i}.
\]
Since \(h_i(0)\ne0\), this chart contains the central cusp.
The open set \(D(x_i)\subset Y_{i,n}\) is identified by
\eqref{eq:framedoverlap} with
\[
 W_{i,n}=\Spec
 S_n[\tau_i,\tau_i^{-1},h_i(\tau_i^2)^{-1}]
 \subset U_n.
\]
The square root is a finite binomial expansion, since its
nonconstant argument lies in the nilpotent ideal \(\mathfrak mS_n\).
Its inverse coordinate map is
\[
 \tau_i=\frac{y_i}{x_i}
 \left(1+\frac{\alpha_i}{x_i^2}
          +\frac{\beta_i}{x_i^3}\right)^{-1/2}.
\]
The cusp equation gives \(\tau_i^2=x_i\); substitution in the
forward map gives \(y_i\). Thus these are inverse open immersions.

Glue \(U_n\) and the \(Y_{i,n}\) along these opens. Transitions
between inside charts pass through \(U_n\), so the cocycle identity
holds on every triple overlap. The formulas commute with reduction
\(S_{n+1}\to S_n\), giving a compatible Cartesian system \(X_n\).
Its special fibre is \(X\): the origin of \(Y_{i,0}\) is the cusp
with ring \(\CC[\tau_i^2,\tau_i^3]\), and its complement has the
prescribed normalization coordinate. The additional points removed
by \(h_i\), at coordinates \(2a_i-a_j\), are covered by \(U\)
unless they are prescribed cusps; each prescribed cusp is covered
by its own inside chart.

The inside charts are flat over \(S_n\), because the equation is
monic in \(y_i\); the outside chart is flat as well. Hence \(X_n\)
is flat. Properness and separatedness are preserved by this
nilpotent thickening of the proper curve \(X\). More explicitly,
universal closedness has the same topological assertion after every
base change. For separatedness, the affine-intersection multiplication
map is surjective modulo \(\mathfrak m\); its cokernel equals its
product with a nilpotent ideal and is therefore zero.

Choose an ample line bundle on \(X\). At each step its lifting
obstruction lies in
\[
 H^2\!\left(X,
   (\mathfrak m^{n+1}/\mathfrak m^{n+2})\otimes_\CC\OO_X\right)=0.
\]
The description of this square-zero ideal uses flatness of the
thickenings. The Picard exact sequence for a square-zero thickening
therefore gives compatible invertible lifts
\cite[Tag 0C6R]{Stacks}; each remains ample. Grothendieck's
algebraization theorem \cite[Tag 089A]{Stacks} produces a proper
algebraization with an ample line bundle, hence a projective family.
The infinitesimal flatness criterion gives flatness along the
special fibre. The nonflat locus is closed and proper over the
local base; its image avoids the closed point and is empty.
Openness of geometric integrality in a flat proper family gives
geometrically integral fibres by the same local-base argument.
The locus where \(\Omega_{\mathcal X/S}\) needs more than two
generators is closed and misses the special fibre. Its proper image
in \(\Spec S\) is therefore empty. Every fibre has embedding
dimension at most two and is locally planar.

A fixed point of \(U\) defines compatible sections of all \(X_n\).
Choose an affine neighborhood of its special point in the
algebraization. Every infinitesimal section factors through this
neighborhood, and the compatible ring maps take values in
\(\varprojlim S_n=S\). They give a section over \(S\).
It lies in the relative smooth locus, since that locus is open
and contains its special point. Distinct fixed points give
disjoint sections. The algebraization retains the full system
of outside charts and overlap maps on the finite thickenings.

Finally make the stated weighted base change. The map to
\(\CC[[u]]/(u^N)\) factors through \(S_n\) whenever
\(4(n+1)\geq N\), so every finite thickening retains the specified
charts and overlap maps. After \(u=v^e\), use \(4e(n+1)\geq N\).
At a central cusp the completed local ring is
\[
 \CC[[u,x_i,y_i]]/(y_i^2-x_i^3-A_i u^4x_i-B_i u^6).
\]
In this ring,
the nonsmooth ideal is generated by \(2y_i\) and
\(3x_i^2+A_i u^4\). It contains
\((4A_i^3+27B_i^2)u^{12}\). Indeed the polynomial identity
in variables \(x,\alpha,\beta\)
\[
 4\alpha^3+27\beta^2
 =(4\alpha^2+6\alpha x^2-9\beta x)(3x^2+\alpha)
 -9(2\alpha x-3\beta)(x^3+\alpha x+\beta)
\]
places the discriminant in the nonsmooth ideal, since the last
cubic equals \(y^2\) in the local ring.
The discriminant condition thus excludes generic singularities
in every cusp completion.
The outside formal charts are smooth. A generic singularity would
have a closure meeting the special fibre, by properness. It cannot
meet the outside smooth locus; faithful flatness of local completion
would preserve a prime avoiding \(u\) at a cusp, contradicting
the displayed power of \(u\) in the nonsmooth ideal.
This proves generic smoothness, and characteristic zero gives
geometric smoothness.
\end{proof}

\subsection{Specialization of all relations}
For a flat projective family of integral locally planar curves,
the relative compactified Picard space of rank-one torsion-free
sheaves of fixed degree is projective; see
\cite[Theorem 8]{Arinkin} and \cite[Theorem 5.4]{MRV}.
A smooth-section rigidification gives a universal sheaf
\cite[Fact 4.4(ii)]{MRV}. In the degree convention of that reference,
the polarization has total \(d+1-g\). Integral fibres have no proper
component subcurves, so the moduli space includes every degree-\(d\)
rank-one torsion-free sheaf. We use the family in
Lemma~\ref{lem:framedplumbing} and its weighted base changes.
To apply the semiuniversal formulation of \cite[Theorem 5.4]{MRV},
let \(R_X\) be its complete local deformation base. Formal
versality gives a continuous homomorphism \(R_X\to S\)
classifying our deformation; proper existence identifies the
pulled-back family with the algebraization above. Projectivity
and the universal sheaf are preserved by this base change.

\begin{lemma}[Saturated relation lattices]\label{lem:lattices}
Let \(R\) be a discrete valuation ring, with fraction field \(K\)
and residue field \(k\). If \(H\) is a finite free \(R\)-module and
\(V_K\subseteq H_K\), then \(V_R=V_K\cap H\) is free and saturated,
and \(V_R\otimes k\to H\otimes k\) is injective.
The same assertion applies to any subspace
\(Q_K\subseteq\Sym^2V_K\).
\end{lemma}
\begin{proof}
If a nonzero \(a\in R\) satisfies \(ah\in V_R\), then \(h\in V_K\),
hence \(h\in V_R\). Thus \(H/V_R\) is torsion-free.
Finite torsion-free modules over a DVR are free, and the inclusion
of \(V_R\) is a direct summand inclusion.
Tensoring with \(k\) remains injective. Apply the same argument
inside the free module \(\Sym^2V_R\).
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:coarse}]
Take a one-parameter smoothing \(\mathcal X\to\Spec R\) of the
curve \(X\) above. It is enough first to prove the bound on its
geometric generic fiber. A line bundle and a finite-dimensional
space of sections on that fiber are defined over a finite
extension of the fraction field. Make that extension and replace
\(R\) by the corresponding DVR.
Properness of the relative compactified Picard extends the line
bundle to an \(R\)-flat rank-one torsion-free sheaf \(\mathcal F\),
after rigidification or further base change.
Its special fiber \(F\) has degree \(d\).

The module \(H=H^0(\mathcal X,\mathcal F)\) is finite and
torsion-free over \(R\), and hence free.
Its generic fiber is \(H^0(\mathcal X_K,\mathcal F_K)\).
The exact sequence obtained by multiplication by a uniformizer
shows that
\[
 H\otimes k\hookrightarrow H^0(X,F)
\]
is injective; surjectivity is not needed.
For the given generic section space \(V_K\), use the saturated
lattice \(V_R=V_K\cap H\).
Let \(V_0\) be the image of \(V_R\otimes_R k\) in \(H^0(X,F)\).
If the quadratic multiplication kernel of \(V_K\) had dimension
greater than \(\bnd(d-g)\),
choose a subspace \(Q_K\) of dimension \(\bnd(d-g)+1\) in that
kernel and put \(Q_R=Q_K\cap\Sym^2V_R\).
Lemma \ref{lem:lattices} preserves all these independent
relations on the special fiber.

Choose \(2d+1\) distinct smooth points of \(X\), and lift them to
disjoint smooth sections after passing to a Henselian or complete
base. The sheaf \(\mathcal F\) is invertible along these sections.
Evaluation of each element of \(Q_R\) is a section of a free
rank-one \(R\)-module. It is zero on the generic fiber, hence zero
over \(R\).

By Lemma \ref{lem:tfclassification}, \(F=\nu_J{}_*\!M\), with
\(\deg M=d-b\) on a curve of genus \(g-b\).
The product in \(H^0(M^2)\) of every specialized relation
vanishes at the chosen \(2d+1\) points.
A nonzero section of \(M^2\) has a zero divisor of degree
\(2(d-b)\leq2d\). Each specialized product is consequently zero.
The independent specialized relations form a subspace of
\(\ker(\Sym^2V_0\to H^0(M^2))\) of dimension
\(\bnd(d-g)+1\). Proposition \ref{prop:centralquadratic}
bounds that kernel by
\[
 \bnd\bigl((d-b)-(g-b)\bigr)=\bnd(d-g),
\]
a contradiction.

We finally pass from this geometric generic fiber to a general curve.
For fixed \(g,d\), consider a smooth local universal family.
Its relative degree-\(d\) Picard scheme is proper.
After a smooth-section rigidification, let \(\mathcal L\) be the
universal line bundle on the curve pulled back to that Picard scheme,
and let \(\pi\) be its projection to the Picard scheme.
Choose a sufficiently positive smooth divisor \(E\) so that
\(H^1(L(E))=0\) uniformly. The spaces of \(c\)-dimensional
sections are realized by the closed zero condition
\[
 \mathcal V\longrightarrow
 \pi_*(\mathcal L(E)|_E)=0
\]
inside \(\Gr(c,\pi_*\mathcal L(E))\).
This is proper over the family base.
Add the Grassmannian of
\(\bnd(d-g)+1\)-planes in \(\Sym^2\mathcal V\), and require their
products to vanish. These are closed conditions: equivalently,
evaluate at \(2d+1\) disjoint smooth sections after an etale
localization. On a degree-\(2d\) line bundle, these evaluations
detect the zero section.
The resulting bad incidence is proper, so its image is closed.
These conditions are invariant under changes of rigidification
and base change, and hence descend to a closed locus in smooth moduli.
There are only finitely many \(c\) to consider, since
\(h^0(L)\leq d+1\) for \(d\geq0\).
The geometric generic fiber of the smoothing lies outside
their union. Its complement is therefore a nonempty open subset of the
irreducible moduli space \(\mathcal M_g\).
This proves the simultaneous assertion for all \(L\) and all
subspaces \(V\).
\end{proof}

\begin{proof}[Proof of Corollary \ref{cor:numerical}]
Completeness and very ampleness follow from Lemma \ref{lem:complete}.
Put \(a=\binom{c+1}{2}\) and \(b=2d+1-g\).
Lemma \ref{lem:petricohomology} gives \(h^0(L^2)=b\).
Direct substitution of \(c=s+t\), \(g=cs+\rho\), and
\(d=g+t-1\) gives
\begin{equation}\label{eq:rankdifference}
 a-b=\binom{t-1}{2}-\binom{s}{2}-\rho.
\end{equation}
For \(\kappa=\dim\ker\mu_{2,L}\), rank-nullity yields
\[
 b_2=\kappa-K+\binom{s}{2}+\rho.
\]
Theorem \ref{thm:coarse} says \(\kappa\leq K\);
nonnegativity of \(\kappa\) and \(b_2\) supplies the lower bounds.
Apply Theorem \ref{thm:maincokernel} to the upper bound for \(b_2\).
\end{proof}

\begin{remark}\label{rem:priorquadratic}
The injectivity assertion for \(d\leq g+1\) is due to
Teixidor i Bigas \cite{Teixidor}. Farkas
\cite[Remark 5.6]{FarkasGaussian} records the estimate
\(\dim\ker\mu_{2,L}\leq a(a+1)\) for \(d\leq g+a+1\).
At \(a=d-g-1\geq1\), the bound above is half that quantity.
Its proof includes all partial nonfree strata; compare
\cite{BallicoTF} for a low-degree injectivity result for nonfree
sheaves. The assertion for incomplete section spaces also follows
by restricting the complete-space multiplication map.
The bound is sharp as a uniform statement: for the canonical
bundle on a general curve with \(g\geq4\),
Max Noether's theorem gives
\[
 \dim\ker\mu_{2,K_C}
 =\binom{g+1}{2}-(3g-3)
 =\binom{g-2}{2}
 =\bnd((2g-2)-g).
\]
\end{remark}

\providecommand{\Wr}{\operatorname{Wr}}
\section{The projective space of quadratic relations}\label{sec:q1}
We now retain the parameters of the line bundle as well as the
quadratic relation. The resulting estimate is stronger than a bound
for the kernel of one multiplication map.

We prove Theorem~\ref{thm:q1} in Sections~\ref{sec:q1}--\ref{sec:q1dimension}.

The proof uses a weighted smoothing of a rational curve with
ordinary cusps. We first count the auxiliary data, then compute
the residue coefficient at every order, and finally compare
relations through arbitrary torsion-free limits.

\subsection{Residual polynomials and the auxiliary inverse}
Let \(X\) have \(h\) ordinary cusps at distinct normalization
coordinates \(a_i\), and put \(P(z)=\prod_i(z-a_i)\).
For the moment \(L\) is invertible of degree \(D=h+t-1\), with
\(h^0(L)=c=s+t\) and \(h=cs+\eta\).
In compatible normalization frames,
\begin{align}
 V&=\{f\in\Pol_D:f'(a_i)=\lambda_i f(a_i)\},\label{eq:q1V}\\
 U&=\{u\in\Pol_e:
 u'(a_i)=(P''(a_i)/P'(a_i)-\lambda_i)u(a_i)\},\quad
 e=h-t-1.\label{eq:q1U}
\end{align}
The space \(U\), of dimension \(s\), represents
\(H^0(\omega_XL^{-1})\), by the differentials \(u\,dz/P^2\).
Choose infinity to be an ordinary point for \(U\). Then \(U\)
has a basis of degrees \(e-s+1,\ldots,e\).

\begin{lemma}\label{lem:q1inverse}
There exist a degree-\(\eta\) polynomial \(Q\), an \(s\)-plane
\(W\subseteq\Pol_N\), \(N=c+s+\eta-1\), and an order-\(s\)
operator \(T=(P/Q)L_W\), where \(L_W\) is the monic differential
operator of order \(s\) with kernel \(W\), such that the space
\[
 H=\{h\in\Pol_N:Th\in V\}
\]
has dimension \(c+s\), and
\[
 0\longrightarrow W\longrightarrow H\xrightarrow{T}V
 \longrightarrow0
\]
is exact. Moreover,
\begin{equation}\label{eq:q1inverse}
 T_xT_y:
 \Sym^2H\cap(x-y)^{2s+2}\Sym^2\Pol_{t+\eta-3}
 \ \xrightarrow{\ \sim\ }\ \ker\mu_{2,V}.
\end{equation}
The roots of \(Q\) may coincide with one another or with the cusps,
and \(U\) may have base points.
\end{lemma}

\begin{proof}
Take
\[
 Q=\frac{\Wr(U)}{P^{s-1}},\qquad
 W=\frac{\Wr_{s-1}(U)}{P^{s-2}}.
\]
Here \(\Wr_{s-1}(U)\) is the span of the signed complementary
Wronskians of a basis of \(U\). A common Robin equation makes
each \(r\)-fold Wronskian vanish at least \(r-1\) times at
every \(a_i\); hence these expressions are polynomial.
Complementary-minor identities give, with compatible signs,
\begin{equation}\label{eq:q1doublewr}
 \Wr(W)=P Q^{s-1},\qquad
 \Wr_{s-1}(W)=Q^{s-2}U.
\end{equation}
The complementary-Wronskian identities are
\[
 \Wr(\Wr_{s-1}(u))=\Wr(u)^{s-1},\qquad
 \Wr_{s-1}(\Wr_{s-1}(u))=\Wr(u)^{s-2}u.
\]
They follow from the adjugate identity for the fundamental
matrix \((u_j^{(i)})_{0\leq i<s,\,1\leq j\leq s}\):
differentiating a cofactor row replaces its last derivative
row, since all terms with two equal derivative rows vanish;
Jacobi's complementary-minor formula then gives the displayed
powers of its determinant. Multiplication of all functions
in an \(r\)-plane by a function \(a\) multiplies its Wronskian
by \(a^r\), which gives \eqref{eq:q1doublewr}.
The degrees at infinity give
\[
 \deg Q=s(e-s+1)-h(s-1)=\eta.
\]
The space \(W\) has a basis of degrees \(N-s+1,\ldots,N\).

Choose columns \(w\) and \(u\) of bases compatible with
\eqref{eq:q1doublewr}, and set \(v=u/P^2\).
The last-row cofactor formula is exactly
\begin{equation}\label{eq:q1cofactors}
 v^Tw^{(j)}=0\ (0\leq j<s-1),\qquad
 v^Tw^{(s-1)}=Q/P.
\end{equation}
In particular
\[
 T h=\frac{\Wr(w_1,\ldots,w_s,h)}{Q^s}.
\]
For \(f\in V\), every \(v_jf\) has only double poles at \(P\),
zero residues, and growth \(O(z^{-2})\) at infinity. Its
primitive vanishing at infinity is
\[
 A_j(f)=-\sum_i
       \frac{u_j(a_i)f(a_i)}{P'(a_i)^2(z-a_i)},
 \qquad A_j(f)'=v_jf.
\]
The apparent poles of \(h=w^TA(f)\) cancel, by
\(\sum_j w_j(a_i)u_j(a_i)=0\), which follows from
\eqref{eq:q1cofactors}. Thus \(h\) is polynomial of degree
at most \(N-1\). Differentiating and using
\eqref{eq:q1cofactors} gives
\[
 h^{(j)}=(w^{(j)})^TA(f)\quad(0\leq j<s),\qquad
 L_Wh=(Q/P)f.
\]
This proves surjectivity of \(T:H\to V\), whose kernel is
exactly \(W\), and the asserted dimension.

To construct the quadratic inverse, write \(f\) for a column basis
of \(V\), \(A\) for the
\(s\times c\) matrix of these primitives, and \(q\) for a
constant symmetric matrix with \(f^Tqf=0\).
For \(u\in U\) put
\[
 F_u(z)=\sum_i\frac{u(a_i)S_q(z,a_i)}
                         {P'(a_i)^2(z-a_i)},\qquad
 S_q(z,w)=f(z)^Tqf(w).
\]
Write \(S_{ab}=(\partial_z^a\partial_w^bS_q)(a_i,a_i)\)
and \(\lambda=\lambda_i\). The relation, symmetry, and Robin
equation give
\[
 S_{00}=0,\qquad S_{10}=\lambda S_{00}=0,\qquad
 S_{11}=\lambda S_{10}=0.
\]
Differentiating \(S_q(z,z)=0\) twice and three times gives
\[
 2S_{20}+2S_{11}=0,\qquad
 2S_{30}+6S_{21}=0,\qquad S_{21}=\lambda S_{20}.
\]
Thus \(S_{j0}=0\) for \(0\leq j\leq3\).
The residue theorem applied, in the second variable, to
\[
 \frac{S_q(z,w)u(w)\,dw}{P(w)^2(z-w)}
\]
gives
\[
 \sum_i\frac{u(a_i)S_q(z,a_i)}
                  {P'(a_i)^2(z-a_i)^2}=0.
\]
There is no residue at \(w=z\), because \(S_q(z,z)=0\),
nor at infinity, where the differential is \(O(w^{-3})dw\).
Differentiating \(F_u\) at each cusp, the numerator derivatives
satisfy its Robin equation and the denominator derivatives
cancel by the last identity. The same-cusp term has a
fourfold zero. Hence \(F_u\in V\), with degree at most \(D-1\).

Set
\[
 h=A^Tw,\quad b=Aqf,\quad C=AqA^T,\quad
 K'=bv^T,\quad K(\infty)=0,\quad a=Kw.
\]
Each component of \(b\) is \(-F_{u_j}\), so the primitive
\(K\) exists rationally, has simple poles only at \(P\), and
is \(O(z^{-2})\) at infinity. Its poles cancel in \(a=Kw\)
by the same cofactor equation. Thus \(a\) is polynomial.
Since \(A'=vf^T\) and \(b=Aqf\),
\[
 C'=v b^T+bv^T=K'^T+K'.
\]
Both sides of \(C=K+K^T\) vanish at infinity, so this identity
follows. For \(0\leq j<s-1\), the cofactor equations give
\[
 K'w^{(j)}=b\bigl(v^Tw^{(j)}\bigr)=0.
\]
Consequently
\[
 h^{(j)}=A^Tw^{(j)},\qquad
 a^{(j)}=Kw^{(j)}\quad(0\leq j<s),\qquad
 L_Wa=(Q/P)b,
\]
and hence \(Ta=b\). Every component of \(a\) belongs to \(H\).
The corrected biform
\begin{equation}\label{eq:q1correctedB}
 B(x,y)=h(x)^Tqh(y)-w(x)^Ta(y)-a(x)^Tw(y)
\end{equation}
satisfies \(T_xT_yB=S_q\) and
\[
 (\partial_x^i\partial_y^jB)(z,z)
 =(w^{(i)})^T(C-K-K^T)w^{(j)}=0
 \quad(0\leq i,j<s).
\]
Successively taking \(i=j\) shows \((x-y)^{2s}\mid B\).
If \(B=(x-y)^{2s}R\), restriction of \(T_xT_yB\) to
the diagonal is
\[
 (-1)^s(2s)!(P/Q)^2R(z,z).
\]
It vanishes, so symmetry supplies two further diagonal
factors. The bidegree of \(B/(x-y)^{2s+2}\) is at most
\(N-2s-2=t+\eta-3\).

Conversely, an operator of order \(s\) in both variables
sends every tensor on the left of \eqref{eq:q1inverse}
to a relation. A tensor in its kernel belongs to \(W\cdot H\),
and has matrix rank at most \(2s\).
A nonzero biform of diagonal order at least \(n\) has
tensor rank at least \(n+1\): at a general diagonal point,
the derivative matrix with indices \(0,\ldots,n'\), where
\(n'\) is its exact diagonal order, has zero entries when
\(i+j<n'\) and nonzero entries on its anti-diagonal.
This matrix has rank \(n'+1\).
For \(n=2s+2\) the two rank bounds are incompatible.
This proves injectivity and completes the proof.
\end{proof}

\subsection{All primary conditions of the auxiliary space}
We describe \(H\) locally, including collision strata and residual
base points.
At a finite point put \(\epsilon=\ord_aP\in\{0,1\}\),
\(m=\ord_aQ\), and let \(a_0<\cdots<a_{s-1}\) be the
vanishing sequence of \(U\). The vanishing sequence of \(W\)
is \(b_0<\cdots<b_{s-1}\), where
\begin{equation}\label{eq:q1localorders}
 \sum a_i=\frac{s(s-1)}2+(s-1)\epsilon+m,\qquad
 b_i=s-1+\epsilon+m-a_{s-1-i}.
\end{equation}
Write \(\tau=z-a\), and let \(W_a\subseteq\CC[[\tau]]\)
be the space of germs of elements of \(W\). Let \(H_a\) consist
of formal germs whose image under \(T\) is regular at \(a\)
and, when \(a\) is a cusp, satisfies the target Robin equation.
For \(n\notin\{b_i\}\), the first term
of \(T(\tau^n)\) is a nonzero constant times
\[
 \prod_i(n-b_i)\tau^{\,n+\epsilon-s-m}.
\]
Subtracting pivot germs of \(W\) in increasing order
therefore gives the following exact local preimages:
\begin{equation}\label{eq:q1localH}
\begin{array}{ll}
 \epsilon=0:&H_a=W_a+\tau^{s+m}\CC[[\tau]],\\
 \epsilon=1,\ a_0=0:
 &H_a=W_a+\tau^{s+m-1}\CC[[\tau]],\\
 \epsilon=1,\ a_0>0:
 &H_a=W_a+
  \CC(\tau^{s+m-1}+\xi\tau^{s+m})+
  \tau^{s+m+1}\CC[[\tau]].
\end{array}
\end{equation}
Each has colength \(m\). In the second line the last \(W\)
pivot is \(s+m\), and all the others are at most \(s+m-2\).
Regularity already imposes the target Robin equation:
the adjoint Lagrange identity says that
\((u/(PQ))L_Wh\) is a meromorphic derivative; its residue
is zero, and one can take \(u(a)\ne0\).
In the third line every \(a_i\geq2\), so regularity alone
has colength \(m-1\). The two jets of orders \(s+m-1,s+m\)
map to independent constant and linear target jets.
The target Robin equation is one additional nonzero
condition. To recover its gluing parameter explicitly, put
\(k=s+m-1\) and write
\[
 T\tau^k=A_0+A_1\tau+O(\tau^2),\qquad
 T\tau^{k+1}=B_1\tau+O(\tau^2),\qquad A_0B_1\ne0.
\]
The Robin equation for \(T(\tau^k+\xi\tau^{k+1})\) reads
\(A_1+\xi B_1=\lambda A_0\). Thus
\(\xi=(\lambda A_0-A_1)/B_1\) and
\(\lambda=(A_1+\xi B_1)/A_0\).

These are all finite conditions. At infinity one subtracts
an element of \(W\) to reduce the polynomial degree from \(N\)
to \(N-s\). The exponent shift of \(T\) is \(h-\eta-s\).
The resulting image degree is
\[
 N-s+h-\eta-s=D.
\]
Thus there is no further condition at infinity.

\begin{lemma}[Primary incidence]\label{lem:q1primary}
Fix integers \(p\geq1,\eta\geq0,t_0\).
At distinct points \(a_i\), choose primary subspaces
\(H_i\subseteq\CC[[z-a_i]]\), meaning that each contains
\((z-a_i)^{n_i}\CC[[z-a_i]]\) for some \(n_i\).
Their colengths satisfy \(m_i\geq1\), with
\(\sum m_i=\eta\). Write \(J_i\) for their missing pivot
orders, and assume
\[
 |J_i|=m_i,\qquad
 \sum_{h\in J_i}h=\frac{m_i(m_i+1)}2,\qquad
 \max J_i<m_i+p.
\]
Let \(H\subseteq\CC[z]\) impose these local conditions.
As the support points and primary subspaces vary, the
incidence of these data with nonzero projective symmetric biforms
\(R\) of bidegree at most \(t_0+\eta-3\) satisfying
\[
 (x-y)^{2p}R\in\Sym^2
        \bigl(H\cap\Pol_{t_0+\eta-3+2p}\bigr)
\]
has dimension at most
\[
 \eta+\binom{t_0-1}{2}-1
\]
if \(t_0\geq3\), and is empty if \(t_0\leq2\).
\end{lemma}

\begin{proof}
Put \(K(t_0)=\binom{t_0-1}{2}\) for \(t_0\geq3\), and zero
otherwise. A local cell is a Schubert cell of \(m\)-planes
in \(\CC[\tau]/(\tau^{2m})\). Its row-echelon dimension is
\[
 \operatorname{ind}(J)=\sum_{h\in J}h-\frac{m(m-1)}2=m.
\]
The hole-sum condition implies \(\max J\leq2m-1\).

We need two elementary local jet facts. Let \(\ell_0=m+p\).
There are exactly \(p\) allowed orders below \(\ell_0\).
A first nonzero homogeneous term of a symmetric tensor
in \(\Sym^2H_i\), of degree less than \(2\ell_0\), uses at most
\(p\) symmetric monomial pairs. A nonzero symmetric
homogeneous polynomial divisible by \((x-y)^{2p}\) needs
at least \(p+1\) pairs. Indeed, substituting
\((x,y)=(e^v,e^{-v})\), a pair with exponents
\((j,d-j)\) becomes a nonzero multiple of
\(\cosh((d-2j)v)\). Vanishing through order \(2p-1\)
is a Vandermonde system at the distinct nodes
\((d-2j)^2\). At most \(p\) columns are independent,
so all such coefficients would be zero.
The first possible total degree is consequently \(2\ell_0\).
At that degree there are exactly \(p+1\) allowed pairs,
and the Vandermonde kernel is one-dimensional, with every
coordinate nonzero. Denote this line by \(\ell_J\).
Different hole sets have different monomial supports,
so they give different lines.
Both the vanishing of all lower jets and membership of
the degree-\(2\ell_0\) jet in \(\ell_J\) are closed linear
conditions.

For fixed primary data, apply the first jet fact to
\(B=(x-y)^{2p}R\).
The diagonal polynomial \(R(z,z)\) is divisible by
\(\prod_i(z-a_i)^{2m_i}\), leaving degree at most \(2t_0-6\).
Its kernel consists of two more diagonal factors.
Repeating with \((t_0,p)\) replaced by \((t_0-2,p+1)\)
gives the uniform vector-space bound
\begin{equation}\label{eq:q1primarykernel}
 \dim\{R\}\leq
 \sum_{j\geq0}\max(0,2t_0-5-4j)=K(t_0).
\end{equation}

We prove the incidence estimate by induction on \(\eta\),
simultaneously for all \(t_0,p\).
For \(\eta=0\) its projective space has dimension \(K(t_0)-1\).
Fix the multiplicities and hole cells, and compactify
their affine cells by their projective Schubert varieties,
while keeping the support points distinct.
If a boundary cell has index \(m'<m\), put \(j=m-m'\).
Every member is divisible by \(\tau^j\), and dividing by
this factor gives a primary space of colength and index
\(m'\) of the same permitted kind. To check this explicitly,
if \(r\) is the first allowed order, the smallest possible
hole sum is \(m(m+1)/2-r\), so \(m'\geq m-r\) and \(r\geq j\).
Delete the first \(j\) holes and subtract \(j\) from the
others. Their number is \(m'\), and their sum is
\[
 m'+\frac{m(m-1)}2-\frac{j(j-1)}2-j(m-j)
 =\frac{m'(m'+1)}2.
\]
Their maximum is less than \(m'+p\).

Thus on the boundary
\[
 H_0=D H',\quad D=\prod_i(z-a_i)^{j_i},\quad
 j=\deg D>0,\quad\eta'=\eta-j,
\]
and
\[
 B_0=D(x)D(y)(x-y)^{2p}R'.
\]
At any changed local cell the old closed degree-\(2\ell_0\)
jet lies in \(\ell_J\), while its boundary pivot set
requires it to lie in a different \(\ell_{J^0}\).
That jet is therefore zero.
If the support disappears completely, \(j_i=m_i\);
division by \(D(x)D(y)\) then gives
\begin{equation}\label{eq:q1lostroot}
 R'(a_i,a_i)=0.
\end{equation}

If \(R'(z,z)\not\equiv0\), every disappeared support point
is a root of this polynomial, and hence has finitely many
choices. Retained support points already belong to \(H'\).
The induction hypothesis bounds this boundary by
\(\eta'+K(t_0)-1\leq\eta+K(t_0)-2\).
If \(R'(z,z)\equiv0\), write \(R'=(x-y)^2R''\);
induction at \((t_0-2,p+1,\eta')\), allowing at most \(j\)
parameters for \(D\), gives
\[
 \eta'+K(t_0-2)-1+j\leq\eta+K(t_0)-2.
\]
When the smaller \(t_0\) has no terms the incidence is empty.

Finally an oversized component of the original incidence
must reach this boundary. Its fixed-support fibre has
dimension greater than \(K(t_0)-1\), since the number of
support parameters is at most \(\eta\). By
\eqref{eq:q1primarykernel} its image in the product of
affine cells is positive-dimensional. Its closure in
the product of projective Schubert varieties and the
projective \(R\)-space must meet the boundary: a proper
variety has only a finite image in an affine variety.
The product pivot Pl\"ucker coordinate cuts that boundary
as an effective Cartier divisor. The closure is integral,
not contained in the divisor, and meets it, so this
intersection has dimension exactly one less than the
component. The boundary estimates just proved give a
contradiction. This completes the induction.
\end{proof}

The spaces in \eqref{eq:q1localH} satisfy the primary
conditions with \(p=s+1\). Indeed their allowed pivot
counts before the conductor are \(r=s,s-1,s+1\), respectively.
Their pivot sums are
\[
 \frac{r(r-1)}2+(r-1)m.
\]
Subtracting from the sum of \(0,\ldots,m+r-1\) gives
the hole sum \(m(m+1)/2\). Their conductor is at most
\(m+s+1\). This includes every collision and residual
base point in Lemma~\ref{lem:q1inverse}.

\begin{proposition}\label{prop:q1centralflag}
Assume \(0\leq\eta\leq c-4\), and choose the \(h\) cusps
sufficiently generally. For \(j\geq1\), let
\(F_j(V)\subseteq\Sym^2V\) be the tensors vanishing to order
at least \(2j\) on the diagonal, and put
\[
 K_j=\sum_{\ell\geq j}\max(0,2t-1-4\ell).
\]
The incidence of \((L,[q])\), with \(h^0(L)=c\) and
\(0\ne q\in F_j(V)\), has dimension at most \(K_j-1\).
\end{proposition}

\begin{proof}
The top derivative term of \(T_xT_y\), at a generic
diagonal point, is nonzero. A biform of exact diagonal
order \(2s+2j\) therefore has image of order \(2j\),
with coefficient
\[
 (-1)^s\frac{(2s+2j)!}{(2j)!}(P/Q)^2.
\]
Thus \(F_j\) corresponds exactly to the primary
incidence with \(t_0=t-2j+2\), \(p=s+j\).
The preceding lemma bounds its dimension, with the
auxiliary \(H\) varying, by \(\eta+K_j-1\).

The data \((H,Q,W)\) recover the actual cusp curve and
line bundle. In fact \(P=\Wr(W)/Q^{s-1}\), normalized
to be monic; Wronskian duality recovers \(U\).
At a cusp where \(U\) does not vanish, its Robin equation
recovers \(\lambda_i\). At a residual base point the
last line of \eqref{eq:q1localH} recovers that equation
from its independent constant and linear image jets.
The primary conditions factor through jets modulo \(Q^2\),
of total length \(2\eta\). Since \(\eta\leq c-4\), we have
\(N\geq2\eta-1\), and polynomial interpolation gives
\[
 \dim H=N+1-\eta=c+s.
\]
Choosing \(W\in\Gr(s,H)\) adds \(cs\) parameters.
The truncation degree is unchanged when \(j\) varies, since
\[
 (t-2j+2)+\eta-3+2(s+j)=N.
\]
The total dimension over the cusp-configuration
space is consequently at most
\[
 cs+\eta+K_j-1=h+K_j-1.
\]
All constructions and recoveries are algebraic on
the finitely many pivot strata. A component failing
to dominate the \(h\)-dimensional configuration space
is avoided by a general configuration; every other
component has general fibre dimension at most \(K_j-1\).

The choice of ordinary infinity introduces no extra
parameter. The Wronskian divisor of \(U\) has degree
\(s(e-s+1)=h(s-1)+\eta\). Preselect more than
\(h+h(s-1)+\eta=hs+\eta\) fixed points on \(\PP^1\).
For every \(U\) under consideration at least one is
neither a cusp nor a Wronskian zero. The finitely
many fixed M\"obius transformations sending these
points to infinity cover the data.
Diagonal order is invariant under each transformation.
Their general configuration conditions may be
intersected, so these finitely many charts prove the assertion
for every varying \(U\).
\end{proof}

\subsection{The residual exterior space and its evaluations}
\begin{lemma}\label{lem:q1exterior}
For the spaces \eqref{eq:q1V}--\eqref{eq:q1U}, the map
\[
 \Omega=\bigwedge^2U\longrightarrow\Pol_{h-2t-4},
 \qquad
 \omega=\sum u\wedge v\longmapsto
 G_\omega=\frac{\sum(uv'-u'v)}P
\]
is injective. The covectors
\[
 \ell_i(\omega)=G_\omega(a_i)/P'(a_i)
\]
define an injection \(\Omega\hookrightarrow\coker(\mu_{2,V})^*\).
\end{lemma}

\begin{proof}
The residual Robin equations make each numerator divisible by \(P\).
Its degree is at most \(2e-2\), since the possible top
Wronskian term cancels, so the quotient degree is at most
\(2e-2-h=h-2t-4\).
To prove injectivity on \(\bigwedge^2U\), represent \(\omega\)
by its alternating
biform of bidegree at most \(e\). If its first Wronskian
is zero, its diagonal order is at least three.
At every subsequent odd diagonal order \(n\geq3\),
write the biform as \((x-y)^nR\), with \(R\) symmetric.
Put \(\lambda_i^{\rm res}=P''(a_i)/P'(a_i)-\lambda_i\).
The Robin equation gives
\[
 nR(a_i,y)+(a_i-y)(R_x-\lambda_i^{\rm res}R)(a_i,y)=0.
\]
At \(y=a_i\) it forces \(R(a_i,a_i)=0\);
after one derivative it gives
\((n-1)R_x(a_i,a_i)=0\).
Thus the diagonal quotient has double zeros at all
\(h\) cusps, and lies in
\(\Pol_{2e-2n-2h}=0\).
Symmetry supplies two additional diagonal factors.
The finite bidegree filtration ends only at the zero
tensor, proving injectivity.

We now construct the induced functional on the multiplication cokernel.
For a source section write
\[
 \frac fP=p(z)+\sum_i\frac{r_i}{z-a_i},\qquad
 p(z)=\sum_{a=0}^{t-1}p_a z^a.
\]
Put \(r=(r_i)^T\), \(\mathbf p=(p_0,\ldots,p_{t-1})^T\),
and \(\mathbf1=(1,\ldots,1)^T\in\CC^h\).
Set \(X=\operatorname{diag}(a_i)\),
\(\mathsf C_{ij}=1/(a_i-a_j)\) for \(i\ne j\) and
\(\mathsf C_{ii}=0\), and
\[
 D_i=\frac{P''(a_i)}{2P'(a_i)}-\lambda_i,\quad
 A=\mathsf C+\operatorname{diag}(D_i),\quad
 E=(\mathbf1,X\mathbf1,\ldots,X^{t-1}\mathbf1).
\]
The source equation is \(Ar+E\mathbf p=0\).
A residual polynomial \(u\) corresponds to the vector
\(\bar u_i=u(a_i)/P'(a_i)\), satisfying
\(A^T\bar u=0\), \(E^T\bar u=0\).
For one wedge define
\[
 S_{ij}=\frac{\bar u_i\bar v_j-\bar v_i\bar u_j}{a_i-a_j}
 \quad(i\ne j),
 \quad S_{ii}=0.
\]
We have the identities
\[
 [X,A]=\mathbf1\mathbf1^T-I_h,\qquad S\mathbf1=0,\qquad
 [X,S]=\Xi:=\bar u\bar v^T-\bar v\bar u^T.
\]
Here \(I_h\) is the identity matrix. Induction on the columns
of \(E\), using \(E^T\bar u=E^T\bar v=0\), gives
\[
 S X^{a+1}\mathbf1
 =X S X^a\mathbf1-\Xi X^a\mathbf1=0
 \quad(0\leq a<t-1),
\]
and hence \(SE=0\). Since \(A^T\bar u=A^T\bar v=0\),
\[
 [X,A^TS+SA]
 =(I_h-\mathbf1\mathbf1^T)S+A^T\Xi+\Xi A
       +S(\mathbf1\mathbf1^T-I_h)=0.
\]
Since the eigenvalues of \(X\) are distinct,
\(A^TS+SA\) is diagonal, with entries
\begin{equation}\label{eq:q1ell}
 \ell_i=-2\sum_{j\ne i}
       \frac{\bar u_i\bar v_j-\bar v_i\bar u_j}{(a_i-a_j)^2}.
\end{equation}
Hence, for two source vectors,
\[
 r^T\operatorname{diag}(\ell)r'
 =(Ar)^TSr'+r^TS(Ar')=0.
\]
The residue of
\((u/P)(v/P)'-(u/P)'(v/P)=G_\omega/P\)
at \(a_i\) is precisely \eqref{eq:q1ell},
which verifies the stated normalization.

Every target section has the unique partial-fraction form
\[
 \frac FP^2=p_2(z)+
 \sum_i k_i\left(\frac1{(z-a_i)^2}
                     -\frac{2D_i}{z-a_i}\right),
 \qquad\deg p_2\leq2t-2.
\]
The \(k_i\) are arbitrary; the formula itself constructs
the target polynomial and its Robin equations.
The functional \(F\mapsto\sum_i\ell_i k_i\)
therefore acts on the actual target and annihilates all
products. If it is zero, every \(\ell_i=0\), and
\(G_\omega\), of degree less than \(h\), is zero.
The injectivity already proved forces \(\omega=0\).
\end{proof}

\section{The all-order elliptic coefficient}\label{sec:q1coeff}
We compute a nonzero coefficient at every Gaussian order.
Put
\[
 R=\mathbb Q[A,B,x,y]/(y^2-x^3-Ax-B),\qquad
 \operatorname{wt}(A,B,x,y)=(4,6,2,3).
\]
On its annulus at infinity set
\[
 x=\tau^2,\quad
 y=\tau^3(1+A/\tau^4+B/\tau^6)^{1/2},\quad
 \omega=\frac{dx}{2y}
   =\frac{d\tau}{\tau^2(1+A/\tau^4+B/\tau^6)^{1/2}}.
\]
The flat basis is
\[
 e_0=1,\quad e_{2a}=x^a\ (a\geq1),\quad
 e_{2a+3}=x^ay\ (a\geq0);
\]
its only missing nonnegative index is one.
For \(j\geq1\), put
\[
 d_j=2j+2,\quad
 S_j(\tau,\sigma)=(\tau-\sigma)^{2j}
               (\tau^2+2j\tau\sigma+\sigma^2),\quad
 G_j=(-1)^j(2j)!(2j+2).
\]

\begin{lemma}\label{lem:q1Qj}
There is a unique homogeneous symmetric tensor \(Q_j\)
of weight \(d_j\) in \(R\otimes_{\mathbb Q[A,B]}R\)
whose specialization at \(A=B=0\) is \(S_j\), whose product
is zero, and, for \(1\leq i<j\), the mixed diagonal
derivative of its Laurent expansion
\[
 \chi_i(\tau)=
  (\partial_\tau^i\partial_\sigma^iQ_j)(\tau,\tau)
\]
has no positive power of \(\tau\).
Its flat coefficients belong to \(\mathbb Q[A,B]\).
\end{lemma}

\begin{proof}
For every positive even \(M\), let \(W_M\) be the
symmetric homogeneous degree-\(M\) polynomials with
no exponent one in either variable. It has dimension
\(M/2\). The first \(M/2\) symmetric diagonal jets,
of orders \(0,2,\ldots,M-2\), give an isomorphism
on \(W_M\). A tensor in their common kernel is
divisible by \((\tau-\sigma)^M\), and its coefficient
of \(\tau\sigma^{M-1}\) would be nonzero unless the
tensor were zero.
This also gives constant linear systems:
in the symmetric monomial basis indexed by
\(0\leq a\leq M/2,\ a\ne1\), the mixed derivative
row of order \(i\) has entry
\[
 (a)_i(M-a)_i+(M-a)_i(a)_i
\]
for \(a<M/2\), and \((M/2)_i^2\) for \(a=M/2\);
here \((a)_i=a(a-1)\cdots(a-i+1)\).
Row \(i=0\) is the product row.
The kernel argument proves invertibility.

Start with the flat lift of \(S_j\).
At increasing positive parameter weights \(0<n<d_j\), write
\(M=d_j-n\). The already determined coefficients
produce a known Laurent tensor, homogeneous of
degree \(M\), regular along the punctured diagonal.
Use the displayed invertible system to cancel its
first \(M/2\) diagonal jets by a unique flat
correction in \(W_M\). Only weights generated by
four and six occur. At \(n=d_j\), subtract the
remaining constant product by a constant tensor.
The resulting product is a regular function on the
affine cubic with no pole at infinity and zero
constant, hence zero on the generic smooth cubic.
It is therefore zero as a polynomial identity.
All systems have rational constant entries, so all
corrections are polynomial in \(A,B\).
This proves existence and uniqueness, including
the constant target correction.
\end{proof}

For a tensor \(Q=\sum q_{fg}f\otimes g\), define
\begin{equation}\label{eq:q1residue}
 \mathfrak h(Q)=\operatorname{Res}_{\infty}
 \left[-\omega\sum q_{fg}f\int xg\omega
       +x\omega\sum q_{fg}f\int g\omega\right],
 \qquad C_j=-\frac{\mathfrak h(Q_j)}{2G_j}.
\end{equation}
All primitives are Laurent primitives at infinity.
They have no logarithmic term: \(f\omega\) is regular
away from infinity on the generic smooth cubic, so
its residue at infinity is zero.
Changing primitive constants changes the expression
by residue-free differentials.
Only finitely many binomial terms of
\((1+A/\tau^4+B/\tau^6)^{\pm1/2}\) can contribute
in a fixed total weight.
Thus \(C_j\) is a polynomial, homogeneous of weight
\(2j+2\), without discriminant denominators.

Let \(B_n(x)\) be the Bernoulli polynomials, normalized by
\[
 \frac{ue^{xu}}{e^u-1}
 =\sum_{n\geq0}B_n(x)\frac{u^n}{n!},\qquad B_n=B_n(0).
\]

\begin{proposition}\label{prop:q1Bernoulli}
For every \(j\geq1\),
\begin{equation}\label{eq:q1Bernoulli}
 C_j(-a^4/3,\,2a^6/27)
 =\frac{(2a)^{2j+2}B_{2j+2}}
             {(-1)^j(2j)!(2j+2)}\ne0\quad(a\ne0).
\end{equation}
In particular every \(C_j\) is nonzero, their
positive weights are pairwise distinct, and
\begin{equation}\label{eq:q1firstC}
 C_1=-A/5,\qquad C_2=B/7,\qquad C_3=A^2/75.
\end{equation}
\end{proposition}

\begin{proof}
Let \(d=2j+2\).
Specialize \(A=-a^4/3,\ B=2a^6/27\).
The normalization of the nodal cubic is
\[
 x=v^2-\frac{2a^2}3,\qquad
 y=v(v^2-a^2),\qquad
 \omega=\frac{dv}{v^2-a^2},
\]
whose affine ring is
\(\{f\in\mathbb Q(a)[v]:f(a)=f(-a)\}\).
Indeed its odd part is \(v\) times a polynomial
in \(v^2\) vanishing at \(a^2\).

The conditions on the low diagonal derivatives
persist under \(\tau=v+O(v^{-1})\).
To check this, write
\[
 Q(b+\delta,b-\delta)=\sum_{h\geq1}b_h(b)\delta^{2h},
\]
then
\[
 \chi_i(b)=4^{-i}
 \sum_{h=0}^i\binom ih(-1)^h(2h)!
                b_h^{(2i-2h)}(b),\qquad b_0=0.
\]
Induction makes boundedness of the first \(i\)
mixed derivatives equivalent to boundedness of
the first \(i\) coefficients \(b_h\).
Under \(\tau=v+O(v^{-1})\), the mean coordinate
changes by terms with bounded coefficients, while
the difference is \(\delta\) times a bounded unit
plus higher odd powers. Substitution and
differentiation preserve these bounds.
On the nodal normalization a bounded polynomial
is constant. Every lower homogeneous component
of degree \(2r\leq2j\) must consequently be a
multiple of \((v-w)^{2r}\). Hence
\[
 Q_j(v,w)=S_j(v,w)+
       \sum_{r=1}^j \beta_r a^{d-2r}(v-w)^{2r}.
\]
Descent is \(Q_j(a,w)=Q_j(-a,w)\).
For the \(r\)-th summand the difference has
degree \(2r-1\) in \(w\), with nonzero leading
coefficient. These conditions determine the
\(\beta_r\) uniquely.

Define
\[
 J_d(z)=\frac{(2a)^d}{2}
 \left[B_d\!\left(\frac z{2a}\right)
       +B_d\!\left(1+\frac z{2a}\right)-2B_d\right].
\]
It is even, has leading term \(z^d\), and has
zero constant. The Bernoulli identities
\(B_d(x+1)-B_d(x)=dx^{d-1}\) and
\(B_d(1-x)=B_d(x)\) give
\[
 J_d(z)-J_d(z-2a)
 =da\bigl[z^{d-1}+(z-2a)^{d-1}\bigr].
\]
They follow directly by comparing the generating
functions \(ue^{xu}/(e^u-1)\); see also
\cite[\S24.4]{DLMF}.
It follows that the polynomial
\begin{equation}\label{eq:q1nodaltensor}
 \widetilde Q_j(v,w)=
 J_d(v-w)+d(vw-a^2)(v-w)^{d-2}
\end{equation}
has all the stated properties and descends.
By uniqueness it equals the specialized \(Q_j\).

Integration by parts, using symmetry, transforms
\eqref{eq:q1residue} into
\[
 \mathfrak h(Q)=2\sum q_{fg}\operatorname{Res}_{\infty}
                       xf\omega\int g\omega.
\]
Here \(x\omega=dv+(a^2/3)\omega\).
The second term has zero residue because its
symmetric sum is a total derivative.
For \(g(a)=g(-a)\),
\[
 g\omega=g(a)\frac{dv}{v^2-a^2}
              +\frac{g(v)-g(a)}{v^2-a^2}\,dv,
\]
and the second summand is polynomial.
The first has formal primitive
\[
 Z(v)=\frac1{2a}\log\frac{v-a}{v+a}
     =-\sum_{r\geq0}\frac{a^{2r}}{(2r+1)v^{2r+1}}.
\]
For a polynomial \(f(v)=\sum f_n v^n\), coefficient extraction gives
\[
 \operatorname{Res}_{\infty}f(v)Z(v)\,dv
 =\sum_{r\geq0}\frac{f_{2r}a^{2r}}{2r+1}
 =\frac1{2a}\int_{-a}^a f(v)\,dv.
\]
The integral here means polynomial antiderivation
and endpoint evaluation.
Consequently
\[
 \mathfrak h(Q_j)=\frac1a\int_{-a}^a Q_j(v,a)\,dv
 =\frac1a\int_{-2a}^0[J_d(z)+da z^{d-1}]\,dz.
\]
The Bernoulli antiderivative
\(B_{d+1}'=(d+1)B_d\), followed by its difference
identity, evaluates the two terms as
\[
 \int_{-2a}^0J_d(z)\,dz=a(2a)^d(1-2B_d),\qquad
 \int_{-2a}^0da z^{d-1}\,dz=-a(2a)^d.
\]
Thus \(\mathfrak h(Q_j)=-2(2a)^dB_d\), which is
\eqref{eq:q1Bernoulli}.
The classical identity
\[
 \zeta(2r)=\frac{(2\pi)^{2r}}{2(2r)!}|B_{2r}|>0
\]
implies \(B_{2r}\ne0\); see \cite[\S25.6]{DLMF}.
Finally the only weight-four, six, and eight
monomials are \(A,B,A^2\).
The values \(B_4=-1/30,B_6=1/42,B_8=-1/30\)
give respectively
\[
 C_1(-a^4/3,2a^6/27)=a^4/15,\quad
 C_2(-a^4/3,2a^6/27)=2a^6/189,\quad
 C_3(-a^4/3,2a^6/27)=a^8/675.
\]
Dividing by the three specialized monomials
proves \eqref{eq:q1firstC}.
\end{proof}

\begin{remark}\label{rem:q1normalization}
For \(Q_j/G_j\) the mixed \(j\)-th diagonal
derivative of the central tensor is \(\tau^2\).
This is the normalization used below.
The constant correction in Lemma~\ref{lem:q1Qj} contributes
to the residue. Since
\[
 -\omega\int x\omega+x\omega\int\omega
 =\bigl(-2\tau^{-1}+O(\tau^{-5})\bigr)\,d\tau,
\]
we have \(\mathfrak h(1\otimes1)=2\). Subtracting a
constant product \(a\) therefore adds \(a\) to
\(-\mathfrak h(Q)/2\).
For example, the full unnormalized \(Q_2\) is
\[
 e_6\otimes1+1\otimes e_6
 -9(e_4\otimes e_2+e_2\otimes e_4)
 +16e_3\otimes e_3
 -8A(e_2\otimes1+1\otimes e_2)-16B(1\otimes1).
\]
Its product is zero because
\(2x^3-18x^3+16y^2-16Ax-16B=0\).
The coefficient formula uses this full tensor,
including its moving-source and target corrections.
\end{remark}

\subsection{The weight-twelve coefficient}
At weight twelve the coefficient has two possible monomials,
\(A^3\) and \(B^2\). The flat tensor \(Q_5/G_5\), with
\(G_5=-43545600\), is as follows.
The labels \(\tau,\sigma\) in the next formulas index the
flat basis: an even power \(n\) means \(e_n=x^{n/2}\),
and an odd power \(n\geq3\) means
\(e_n=x^{(n-3)/2}y\).
Write its parameter-weight components as \(q_{5,n}\).
The only nonzero ones are
\begin{align*}
q_{5,0}&=-\frac{(\tau-\sigma)^{10}
            (\tau^2+10\tau\sigma+\sigma^2)}{43545600},\\
q_{5,4}&=\frac{A}{5443200}
 \bigl(101\tau^8-372\tau^6\sigma^2
       +1472\tau^5\sigma^3-1890\tau^4\sigma^4\\
 &\hspace{37mm}
       +1472\tau^3\sigma^5-372\tau^2\sigma^6+101\sigma^8\bigr),\\
q_{5,6}&=\frac{B}{680400}
 \bigl(91\tau^6-459\tau^4\sigma^2+800\tau^3\sigma^3
                         -459\tau^2\sigma^4+91\sigma^6\bigr),\\
q_{5,8}&=-\frac{A^2}{340200}
                 (131\tau^4-78\tau^2\sigma^2+131\sigma^4),\\
q_{5,10}&=-\frac{73AB}{85050}(\tau^2+\sigma^2),\qquad
q_{5,12}=-\frac{2B^2}{1701}.
\end{align*}
The \(q_{5,12}\) entry is the constant target correction.
The residue contributions follow from a finite sum. Put
\[
 E_n(\tau)=
 \begin{cases}
 (1+A/\tau^4+B/\tau^6)^{-1/2},&n\text{ even},\\
 1,&n\text{ odd},
 \end{cases}
 \qquad E_n(\tau)=\sum_{u\geq0}e_{n,u}\tau^{-u}.
\]
The nonzero coefficients, when \(n\) is even, are
\[
 e_{n,u}
 =\sum_{\substack{p,q\geq0\\4p+6q=u}}
 \binom{-1/2}{p+q}\binom{p+q}{p}A^pB^q.
\]
For one ordered tensor \(e_a\otimes e_b\),
\begin{equation}\label{eq:q1finiteh}
 \mathfrak h(e_a\otimes e_b)
 =\sum_{u+v=a+b}e_{a,u}e_{b,v}
       \left(\frac1{b-v+1}-\frac1{b-v-1}\right).
\end{equation}
There are no zero denominators: if \(b\) is even
then \(v\) is even, and if \(b\) is odd then \(v=0\)
and \(b\geq3\). Formula~\eqref{eq:q1finiteh}
comes by integrating the two powers in
\eqref{eq:q1residue}; the residue at infinity
is the negative Laurent coefficient.
Applying it to the displayed ordered monomials gives
the complete contribution table for
\(-\mathfrak h(Q_5/G_5)/2\):
\[
\begin{array}{c|c}
\text{flat parameter weight}&\text{contribution}\\ \hline
0&-2(5A^3+33B^2)/11609325\\
2&0\\
4&118A^3/4465125\\
6&17B^2/42525\\
8&-278A^3/637875\\
10&0\\
12&2B^2/1701
\end{array}
\]
Summing the contributions gives
\[
 C_5=-\frac{2A^3}{4875}+\frac{B^2}{637}.
\]

\section{Relations over an arbitrary valued smoothing}\label{sec:q1arcs}
We prove the comparison needed to use the coefficients
\(C_j\) for actual relations. Keep the original \(g\)
cusps, put \(P_{\rm all}(z)=\prod_{i=1}^g(z-a_i)\),
and take the weighted smoothing
\[
 y_i^2=x_i^3+A_i u^4x_i+B_i u^6.
\]
Lemma~\ref{lem:framedplumbing} constructs this family with the
specified annular maps. On every finite base thickening its
outside chart is the complement of the cusp preimages in the
rational normalization. These identifications give compatible
formal trivializations.
We use the proper relative compactified Picard
space of \cite{Arinkin,MRV}.

Take an actual projective relation on the geometric
generic fibre. After finite extension and completion,
its base is \(R=\CC[[v]]\), with uniformizer \(v\), and we may
write \(u=v^e\), where \(e\geq1\) is the ramification index.
The unit in this equation is absorbed by an \(e\)-th root
after a finite extension.
The line bundle, the sections, and the relation may
vary at all integer powers of \(v\), not only at
multiples of \(e\).

\subsection{Completeness at every torsion-free centre}
Let the special sheaf be nonfree at a set \(J\) of
\(b\) cusps. The local classification in
Lemma~\ref{lem:tfclassification} writes it as
\(\nu_{J*}M\), where the partial normalization has
genus \(g'=g-b\) and \(\deg M=d-b\).
A \(k\)-dimensional polynomial section space on
this curve has ramification weight at least \(k-1\)
at each remaining cusp. If a section is nonzero
there, its first jet is determined by its value;
otherwise every section vanishes to order at
least two. The total Wronskian weight is at most
\(k(d-b-k+1)\), so
\[
 0\leq g'-k(k-t).
\]
For \(k=c\) this says \(b\leq\rho\). For \(k=c+1\)
it would say \(0\leq\rho-b-c-s-1<0\).
Therefore every relevant special sheaf has
\[
 h^0(M)=c,\qquad h^1(M)=s,\qquad
 \rho'=\rho-b.
\]
Saturated section and relation lattices, as in
Lemma~\ref{lem:lattices}, give a nonzero central
relation \(q_0\) on the partial normalization.
Equivalently, evaluate at \(2d+1\) smooth sections:
their zero values specialize, and a section of
\(M^2\), of degree \(2(d-b)\), with these zeros
must vanish.

Let \(\mathcal F\) be the extended sheaf on the DVR family and put
\(\mathcal G=\mathcal Hom(\mathcal F,\omega_{\mathcal X/R})\).
The inverse-ideal calculation below shows that \(\mathcal G\)
is flat and that its formation commutes with reduction at each
nonfree point; at the other points \(\mathcal F\) is invertible.
Serre duality and the displayed completeness calculation give
\(h^0(\mathcal G_K)=h^0(\mathcal G_0)=s\).
The finite module \(H^0(\mathcal X,\mathcal G)\) is free of rank
\(s\), and its reduction injects into \(H^0(\mathcal G_0)\)
by the uniformizer exact sequence. Both spaces have dimension
\(s\), so the reduction is an isomorphism. Thus every residual
section lifts, and these lifts form a basis.

\subsection{A Picard normal form}
Arbitrary transition functions need not have
positive weight. We first put them in a normal
form that preserves the outside degree bound.
For \(\tau_i=z-a_i\), the central \v{C}ech quotient is
\[
 \frac{\bigoplus_i\CC((\tau_i))}
 {\OO(\PP^1\setminus\{a_i\})+
             \bigoplus_i\CC[[\tau_i^2,\tau_i^3]]}.
\]
Its basis consists of the \(g\) gap classes
\(\tau_i\). Indeed subtract the rational function
formed by all negative principal parts, normalized
to vanish at infinity. The remaining power series
is uniquely a multiple of \(\tau_i\) plus an
inside series with no linear term. Independence
follows because a rational function with no poles
and regular at infinity is constant.

After fixing the central line bundle, logarithms
of the remaining transitions are \(v\)-adic.
At each successive \(v\)-order apply this
central reduction. Lift an inside even monomial
by a power of \(x_i\), and an odd monomial of
degree at least three by a power of \(x_i\) times
\(y_i\). The lift changes only higher \(v\)-orders.
Iteration gives transitions
\begin{equation}\label{eq:q1Picard}
 \exp(\lambda_i(v)\tau_i),\qquad\lambda_i(v)\in\CC[[v]].
\end{equation}
Every outside gauge used is coefficientwise
rational, has poles only at the original cusps,
and is regular at infinity. Thus the source
growth bound remains \(d\), and the paired
residual growth bound remains \(-d-2\).
This construction is formal patching on finite
thickenings: the outside chart is affine, the
inside rings are local, and their line bundles
are trivial there. On an overlap, after inverting
\(x_i\), the nilpotent square-root expansion on
each thickening gives exactly the Laurent
\(\tau_i\)-ring used above.

Assign weight \(1/e\) to \(v\) and weight one
to every local parameter. Every nonconstant
term of \eqref{eq:q1Picard} and its inverse has
strictly positive weight, including the terms
of \(\exp(\lambda_i(0)\tau_i)\).
These positive weights preserve the lowest-weight tensor under
the resulting changes of frame.

\subsection{The point-ideal chart and both valuation regimes}
An actual nonfree family is, locally and up to an
invertible twist,
\begin{equation}\label{eq:q1pointideal}
 I=(x-a,y-b),\qquad
 b^2=a^3+\alpha a+\beta,\quad a,b\in(v),\quad
 \alpha=A v^{4e},\quad\beta=Bv^{6e}.
\end{equation}
The ideal and its inverse are taken in the total quotient ring of
\[
 R_{\rm loc}=\CC[[v,x,y]]/(y^2-x^3-\alpha x-\beta).
\]
For families with ordinary nodes and cusps, the
product of the curve factors and the invertible
Picard space maps smoothly and surjectively to
the compactified Jacobian by tensoring point
ideals; see \cite[proof of Theorem 4.1]{EK}.
Smoothness lifts the valued
point after a residue-field extension and
completion. On the \(|J|\) nonfree factors the
invertible twist has degree \(d+|J|\).
Dividing the outside source frame by
\(G_J(z)=\prod_{i\in J}(z-a_i)\) restores growth
\(d\). Thus the local source is \(I/\tau\)
and its paired dual is \(\tau I^{-1}\).
Both have central module \(\tau\CC[[\tau]]\).

The fractional ideal \(I^{-1}\) has
\(\CC[[v,x]]\)-generators \(1,z_0\), where
\[
 z_0=\frac{y+b}{x-a}.
\]
The exact identities
\[
 (y-b)z_0=x^2+ax+a^2+\alpha,\quad
 xz_0=y+b+az_0,\quad
 yz_0=x^2+ax+a^2+\alpha+bz_0
\]
show that \(1,z_0\) generate a submodule of \(I^{-1}\).
For the reverse inclusion, write \(S_0=\CC[[v,x]]\), so
\(R_{\rm loc}=S_0\oplus S_0y\). If \(f\in I^{-1}\), write
\((x-a)f=r+sy\), with \(r,s\in S_0\). Regularity of
\(f(y-b)\) implies that its \(y\)-coefficient
\((r-bs)/(x-a)\) lies in \(S_0\). Hence
\(r-bs=(x-a)r_1\) and
\[
 f=r_1+s\frac{y+b}{x-a}.
\]
These two generators are independent over \(S_0\), since
the \(y\)-coefficient of \(r_1+sz_0=0\) is \(s/(x-a)\).
Thus \(I^{-1}=S_0\oplus S_0z_0\); its monomials
\(x^r,z_0x^r\), \(r\geq0\), form a flat formal basis.
At \(v=0\), the generators specialize to \(1,\tau\), the
normalization module, proving compatibility with reduction.

If \(\ord_v(a)\geq2e\), the point equation gives
\(\ord_v(b)\geq3e\). Call this the balanced case.
Define, for \(n\geq2\),
\[
 \phi_n(\tau)=
 \begin{cases}\tau^n,&n\ {\rm even},\\
  \tau^n(1+\alpha/\tau^4+\beta/\tau^6)^{1/2},
       &n\geq3\ {\rm odd},
 \end{cases}
\]
Here \(\phi_{2r}(a,b)=a^r\) and
\(\phi_{2r+3}(a,b)=a^r b\). A flat source basis is
\((\phi_n(\tau)-\phi_n(a,b))/\tau\), \(n\geq2\).
Its central indices are \(1,2,\ldots\);
every annular term has weight at least \(n-1\).
The dual basis \(\tau x^r,\tau z_0x^r\) has
weights at least \(2r+1,2r+2\).
Every nonzero exterior tensor of two actual
residual sections therefore has weight at
least three.

Otherwise choose \(w^2=a\) after a finite extension,
rename the uniformizer and ramification index so that \(u=v^e\),
and choose the sign so that
\[
 b=w^3(1+\alpha/w^4+\beta/w^6)^{1/2},\qquad
 \zeta=\ord_v(w)/e\in(0,1).
\]
This is the neck case. Change the source to
\(I/(\tau-w)\), and pair the dual inversely.
The apparent moving pole cancels in the divided
differences
\[
 D_n(\tau,w)=\frac{\phi_n(\tau)-\phi_n(w)}{\tau-w}.
\]
The complete identities for both exponent signs are
\begin{align*}
 \frac{\tau^r-w^r}{\tau-w}
   &=\sum_{j=0}^{r-1}\tau^{r-1-j}w^j\quad(r\geq1),\\
 \frac{\tau^{-h}-w^{-h}}{\tau-w}
   &=-\sum_{j=1}^{h}\tau^{-j}w^{-(h+1-j)}
       \quad(h\geq1).
\end{align*}
A deformation monomial of weight \(c_0=4p+6q\)
multiplies \(\tau^{n-c_0}\).
For positive exponent the divided-difference
terms have nonnegative \(v\)-valuation and weight
at least \(\zeta(n-1)\).
For \(n-c_0=-h<0\), their weights are
\[
 n-1+(1-\zeta)(h+1-j),
\]
and their coefficient \(v\)-weights are
\[
 c_0-\zeta(h+1-j)\geq n+(1-\zeta)h>0.
\]
The zero exponent has zero divided difference.
Thus all \(D_n\) are \(v\)-regular with weight
bounded below by \(\zeta(n-1)\).
The actual paired residual module is \((\tau-w)I^{-1}\), with
\(\CC[[v,x]]\)-generators
\[
 (\tau-w)x^r,\qquad
 \frac{x^r(y(\tau)+b)}{\tau+w}=x^rD_3(\tau,-w),\quad r\geq0.
\]
Here \(\phi_3(-w)=-b\). The same positive- and negative-exponent
identities, with \(-w\) in place of \(w\), prove their
\(v\)-regularity and the lower weight bounds
\(2r+\zeta\) and \(2r+2\zeta\), respectively. Thus the actual
residual functions admit \(v\)-regular annular expansions in
this first completion before any auxiliary frame is used.

We need a second completion, and must keep track
of its possible negative \(v\)-powers.
Divide by \(1+\tau/w\), whose nonconstant
terms and inverse have positive weight, to
obtain the source
\[
 \varphi=\frac{wI}{x-a}.
\]
Expand \((x-a)^{-1}=-a^{-1}\sum_{r\geq0}(x/a)^r\).
This is a flat ordinary-cusp expansion with
indices \(0,2,3,\ldots\).
Each new geometric-series step raises weight
by \(2(1-\zeta)>0\); the original source
indices are bounded by \(\zeta(n-1)\).
All weights lie in the discrete group \((1/e)\mathbb Z\).
For a fixed weight bound, \(\zeta(n-1)\) bounds the original
index and \(2(1-\zeta)\) bounds the number of geometric-series
steps. Consequently every bounded-weight flat block is finite.
Intrinsic square-root terms preserve
weight but their \(v\)-orders tend to infinity.
We use the \(v\)-adic topology inside each
bounded-weight block, and no unbounded
interchange of the two expansions.

Let \(D_*\) be the smallest weight of an actual
source biform. The degree-\(D_*\) blocks in
the \(I/(\tau-w)\) and \(\varphi\) frames agree,
since their connecting unit has constant term
one and positive remaining weights.
The first frame is \(v\)-regular.
If a coefficient of the finite flat critical
block in the second frame had negative
\(v\)-order, choose its largest index sum \(N\).
Its leading annular monomial has degree \(N>D_*\);
smaller index sums cannot cancel it, since
intrinsic square-root terms only lower degree.
The coefficient is therefore a negative
\(v\)-power in the \(v\)-regular first frame,
a contradiction. Descending on \(N\) excludes
all negative \(v\)-powers in the critical
flat block.

In the paired \(\varphi\) frame, dual generators are
\[
 A_r=(x-a)x^r/w,\qquad B_r=(y+b)x^r/w.
\]
For two \(A\)'s the exterior weight is at least
\(2(r+s)+2\zeta>2\), since \(r\ne s\).
For two \(B\)'s it is at least
\(2(r+s)+4\zeta>2\).
For \(A_r\wedge B_s\) with \(r+s\geq1\), it is
at least \(2(r+s)+3\zeta>2\).
The remaining exterior is exactly
\[
 A_0(\tau)B_0(\sigma)-A_0(\sigma)B_0(\tau)
 =
 \frac{x(\tau)y(\sigma)-x(\sigma)y(\tau)
       +b(x(\tau)-x(\sigma))
       -a(y(\sigma)-y(\tau))}{w^2}.
\]
Its three terms have weights
\(5-2\zeta,\ 2+\zeta,\ 3\), all strictly
greater than two. Actual section coefficients
are \(v\)-regular in these displayed generators,
so the same strict bound holds for every
actual residual exterior tensor. The paired change from the first
frame multiplies a residual function by \(1+\tau/w\).
This unit and its inverse have constant term one and only
positive remaining weights, so the bound greater than two
holds also in the actual first frame. Global primitives and
residues are formed there; the auxiliary completion is used
only for this controlled weight comparison.

The outside change at all neck points is the
product of \((z-a_i)/(z-a_i-w_i)\).
It has degree zero at infinity, central value
one, and coefficients with poles only at the
original cusps. At other cusps it is a regular
unit with positive \(v\)-order corrections.
The outside source degree \(d\) and residual
degree \(-d-2\) therefore remain unchanged.

\subsection{Finite symbols of a relation}
Choose a representative \(q(v)\) of the projective relation
whose coefficients lie in the DVR and are not all divisible by
\(v\). Its product vanishes identically.
The outside biform has coefficient expansion
\[
 S(v;z,w)=\sum_{m\geq0}v^mT_m(z,w).
\]
Every \(T_m\) is symmetric, is rational with
poles only at the original cusps, has growth
at most \(d\) in each variable, and has zero
diagonal. At a nonfree chart the generic-zero
product is zero in the torsion-free total
ambient ring.

Let \(q_0\in F_k\setminus F_{k+1}\) on that
partial normalization, and take the smallest
source-biform weight \(D_*\) across all cusps,
using the frames just constructed.
At a free cusp the only weight-zero flat tensor is a constant
multiple of \(1\otimes1\), and the zero product forces its
coefficient to vanish. At a nonfree cusp all source weights
are positive by the preceding bounds. Thus
\begin{equation}\label{eq:q1D}
 0<D_*\leq2k+2.
\end{equation}
Indeed the central source is \(G_J\) times the source on the
partial normalization. Let \(S_0(x,y)\) be the biform representing
\(q_0\) there, and put
\[
 P_{\rm free}(z)=\prod_{i\notin J}(z-a_i),\qquad
 S_{\rm all}(x,y)=G_J(x)G_J(y)S_0(x,y).
\]
For a biform \(S\) vanishing to order at least \(2k\) on the
diagonal, write
\[
 \gamma_k(S)=(\partial_x^k\partial_y^kS)|_{x=y}.
\]
This differs by the nonzero factor \((-1)^k(2k)!\) from the
diagonal quotient used in the coarse bound. Then
\[
 \frac{\gamma_k(S_{\rm all})}{P_{\rm all}^2}
 =\frac{\gamma_k(S_0)}{P_{\rm free}^2}.
\]
Its normalized polynomial has degree at most
\(2t-2-4k\), which is less than \(g-b\), and is nonzero at some
free cusp. This proves the upper bound
in \eqref{eq:q1D}.

Fix an order \(m\) at which a term of critical weight \(D_*\)
occurs, and put \(M=D_*-m/e\). The total Laurent degree of
such a term is an integer, so \(M\in\mathbb Z\).
Every local Laurent term of \(T_m\) has
total degree at least \(M\). Suppose that
its previous diagonal Gaussians vanish.
Its \(j\)-th Gaussian has local order
at least \(M-2j\). Whenever that order is
nonnegative, the Gaussian is polynomial,
with degree at most \(2d-4j\).
To verify the degree even before regularity
is known, clear the biform denominators by
\(P_{\rm all}(x)^NP_{\rm all}(y)^N\).
Division by \((x-y)^{2j}\) lowers both
numerator degrees by \(2j\); on the diagonal
the denominator then removes \(2Ng\).
This leaves exactly the bound \(2d-4j\).

Since \(s\geq2\), one has \(3g>2d\) and
\(4g>2d\). Fix \(m\) with \(M=2j+2\geq4\).
Starting with \(\gamma_0(T_m)=0\), induction on
\(\ell<j\) gives \(\gamma_\ell(T_m)=0\): once the
previous rows vanish, its local order is at least
\(M-2\ell\geq4\) at every cusp, whereas its polynomial
degree is at most \(2d-4\ell<4g\).
The next Gaussian has order at least two at every cusp, so
\begin{equation}\label{eq:q1hj}
 h_j=\frac{\gamma_j(T_m)}{P_{\rm all}^2}
       \in\Pol_{2t-2-4j},\qquad
 m=e(D_*-2j-2)\in\mathbb Z_{\geq0}.
\end{equation}
There is at most one polynomial for every \(j\geq1\);
set \(h_j=0\) when the displayed order \(m\) is negative.
For \(M=2r+1\geq3\), the same induction on
\(\ell<r\) uses \(M-2\ell\geq3\) and \(3g>2d\).
It gives diagonal order at least \(2r=M-1\).

The tuple in \eqref{eq:q1hj} is not zero.
Choose the earliest \(v\)-order \(m\) of a nonzero
critical flat block, at any cusp, and put \(M=D_*-m/e\).
Its degree-\(M\) component is a nonzero homogeneous polynomial:
every intrinsic square-root or point-coordinate contribution
at this order would have come from an earlier critical block.
In a free or neck frame it omits exponent one in either
variable; in a balanced frame it omits exponent zero.
At degree zero the only possible free or neck polynomial
is a constant, and the balanced space is zero.
At degree two the possible polynomials are multiples of
\(\tau^2+\sigma^2\) and \(\tau\sigma\), respectively.
The zero-diagonal equation eliminates all of them.
Degree one is excluded by the respective gaps.
If \(M\geq3\) were odd, the diagonal order just proved
would make the polynomial a multiple of
\[
 (\tau+\sigma)(\tau-\sigma)^{M-1}.
\]
Its coefficients of \(\tau\sigma^{M-1}\) and \(\sigma^M\)
are \(2-M\) and one, respectively, contradicting the
corresponding gap. Thus \(M=2j+2\geq4\).
Diagonal order \(2j\) leaves the one line
\[
 (\tau-\sigma)^{2j}
             (\tau^2+2j\tau\sigma+\sigma^2)
\]
in a free or neck frame, and the line
\(\tau\sigma(\tau-\sigma)^{2j}\) in a balanced frame.
The mixed \(j\)-th derivatives on the diagonal of these
two generators are, respectively,
\[
 (-1)^j(2j)!(2j+2)\tau^2,
 \qquad (-1)^j(2j)!\tau^2.
\]
Hence \(h_j\) has nonzero value at this cusp.
This proves nonvanishing, including a first
block supported at a nonfree cusp.

Put \(\alpha_i=A_i v^{4e}\) and \(\beta_i=B_i v^{6e}\).
At a free cusp, the uniqueness in Lemma~\ref{lem:q1Qj}
gives the critical-block decomposition
\begin{equation}\label{eq:q1trajectory}
 \sum_j P_{\rm all}'(a_i)^2 h_j(a_i)\,
       v^{e(D_*-2j-2)}\frac{Q_j(\alpha_i,\beta_i)}{G_j}.
\end{equation}
More precisely the displayed expression is read in total weight
\(D_*\). Here is the finite descending induction. Regularity in
\(v\) bounds every flat index sum by \(D_*\). Take the largest
remaining index sum \(N\); there is no intrinsic contribution
from a larger flat index. The Gaussian vanishing above makes this
block zero unless \(N=2j+2\geq4\), and in that case the gap
condition leaves exactly the line \(S_j\). Its coefficient is
\(P_{\rm all}'(a_i)^2h_j(a_i)/G_j\). Subtract that coefficient
multiplied by \(v^{e(D_*-N)}Q_j(\alpha_i,\beta_i)\).

This subtraction preserves the full product-zero equation.
For every smaller Gaussian order, the subtracted tensor has no
positive Laurent power, by Lemma~\ref{lem:q1Qj}; hence the
required lower positive jets are unchanged. Continue with the
next smaller flat index sum. Finiteness makes the induction
terminate. At index zero the full product equation fixes the
constant-target correction, and the remainder is zero.
This proves \eqref{eq:q1trajectory}. Its polynomials \(h_j\)
are extracted from the given relation; the dimension count below
allows them to vary throughout the spaces in \eqref{eq:q1hj}.
If \(D_*=2k+2\), then
\[
 h_k=\Gamma_k(q_0),\quad
 \Gamma_k=\gamma_k/P_{\rm free}^2,
\]
and all other indices are less than \(k\).
If \(D_*<2k+2\), all indices are less than
\(k\) and at least one of them is nonzero.

\subsection{The global residue equation}
Choose a basis \(f=(f_1,\ldots,f_c)^T\) of lifted source
sections, and write \(q(v)\) for the symmetric coefficient
matrix of the relation in this basis. Write
\(H_\theta(v,z)\,dz\) for a lifted residual section in the
outside dual frame, and let
\(B_\theta=(B_\theta^{f_1},\ldots,B_\theta^{f_c})^T\)
be its column of primitives defined below.
Each product \(f_aH_\theta dz\)
is canonical and has zero local residue
at every parameter order.
Indeed a local regular function is an
even power series in \(\tau\) plus \(y\)
times an even power series, whereas
\[
 \frac{dx}{2y}
 =\tau^{-2}(1+\alpha/\tau^4+\beta/\tau^6)^{-1/2}d\tau.
\]
The even part has only even exponents, and
in the odd part the square root cancels,
leaving a regular multiple of \(\tau d\tau\).
The assertion also holds at a nonfree point
because \(I I^{-1}\subseteq R_{\rm loc}\).
Outside growth is \(O(z^{-2})dz\).
There is therefore a unique rational
primitive, coefficient by coefficient,
vanishing at infinity:
\[
 (B_\theta^{f_a})'=-f_aH_\theta.
\]
The differential
\begin{equation}\label{eq:q1globalres}
 \mathcal T_{\theta\wedge\psi}\,dz
 =
 \bigl[H_\theta f^Tq(v)B_\psi
       -H_\psi f^Tq(v)B_\theta\bigr]\,dz
\end{equation}
is \(O(z^{-3})dz\) at infinity, so the
sum of its local residues is zero.
Primitive constants add only residue-free
canonical products. A paired change
\(f\mapsto rf,\ H\mapsto H/r\) leaves the
products, primitives, and
\eqref{eq:q1globalres} unchanged.

A source biform of weight \(D_*\) and a
residual exterior of weight \(R_*\)
contribute at parameter weight
\(D_*+R_*-2\); this follows by counting
the two dualizing factors and one
primitive in \eqref{eq:q1globalres}.
Every nonfree point has \(R_*>2\), as
proved above, and contributes nothing
at parameter weight \(D_*\).
At a free point only the central exterior
indices \((0,2)\) can contribute.
Positive \(v\)-order motions of residual
coefficients would raise this weight;
the intrinsic square-root terms are
already retained in \(C_j\).

The scalar is computed as follows.
In a local paired frame write the two
residual functions as
\(\theta_0+\theta_2\tau^2+\cdots\) and
\(\psi_0+\psi_2\tau^2+\cdots\), and put
\(W_{02}=\theta_0\psi_2-\theta_2\psi_0\).
The computation of the Wronskian in
Lemma~\ref{lem:q1exterior} gives
\[
 \ell_i=2P_{\rm all}'(a_i)^2 W_{02}.
\]
For residual functions \(1,x\), the local
integrand in \eqref{eq:q1globalres} is
exactly the integrand defining
\(\mathfrak h(Q)\). A local Laurent
residue is the negative of
\(\operatorname{Res}_\infty\).
The \(j\)-th contribution of
\eqref{eq:q1trajectory} is consequently
\[
 -\frac{\mathfrak h(Q_j)}{G_j}
       P_{\rm all}'(a_i)^2 h_j(a_i)W_{02}
   =\ell_i C_j(A_i,B_i)h_j(a_i).
\]
At a free point of a partial normalization,
the central residual polynomial is
\(G_J\) times its partial-normalized
polynomial. Its Wronskian quotient gains
\(G_J\), and division by
\(P_{\rm all}'(a_i)=G_J(a_i)P_{\rm free}'(a_i)\)
cancels that factor.
Thus \(\ell_i\) is precisely the
partial-normalized covector of
Lemma~\ref{lem:q1exterior}.
We have proved the necessary equation
\begin{equation}\label{eq:q1necessary}
 \boxed{\ \sum_{i\notin J}\ell_i
              \sum_j C_j(A_i,B_i)h_j(a_i)=0
              \quad\text{in }\Omega^*. \ }
\end{equation}

\section{The dimension estimate}\label{sec:q1dimension}
\begin{lemma}\label{lem:q1separated}
Fix the central partial-normalized datum.
For every fixed nonzero tuple
\(h_j\in\Pol_{2t-2-4j}\), the locus of
\((A_i,B_i)\in\AA^{2g}\) satisfying
\eqref{eq:q1necessary} has dimension \(2g-m_0\).
\end{lemma}

\begin{proof}
For \(g'=g-b\), Lemma~\ref{lem:q1exterior}
embeds \(\Omega\) in \(\Pol_E\), where
\(E=g'-2t-4\), and \(\dim\Omega=m_0\).
Choose \(j\) with \(h_j\ne0\).
It is nonzero at at least
\(g'-(2t-2-4j)>E\) free cusps.
At these cusps the polynomial
\[
 p_i(A,B)=\sum_j C_j(A,B)h_j(a_i)
\]
is nonconstant, since the nonzero \(C_j\)
have distinct positive weights.
Their corresponding \(\ell_i\)'s span
\(\Omega^*\): an annihilated \(\omega\)
would have \(G_\omega\) vanishing at
more than \(E\) distinct points.
Each nonconstant polynomial
\(\AA^2\to\AA^1\) is surjective and flat,
with all fibres of dimension one.
Surjectivity follows by restricting to
a line on which it is nonconstant;
flatness follows from torsion-freeness
over the PID \(\CC[p_i]\).
The product of these maps is therefore
flat onto the active coordinate space.
Pulling back the kernel of the
surjective linear map
\((z_i)\mapsto\sum z_i\ell_i\)
cuts codimension \(m_0\).
The inactive and nonfree parameter pairs
are free, so the total dimension is
\(2g-m_0\).
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:q1}]
Choose one cusp configuration for which
Proposition~\ref{prop:q1centralflag}
holds on every partial normalization
at \(b\leq\rho\) points.
There are finitely many subsets and
nonempty Gaussian orders, and forgetting
any selected cusps is a dominant
configuration map. Thus a single
nonempty open configuration set suffices.

Here is a projective ambient space for
all relations. On the relative compactified
Picard let \(\mathcal F\) be the universal sheaf, and let
\(\pi\) be the projection of the universal curve to that Picard
space. Take a sufficiently large smooth divisor \(E\), so that
\(\pi_*\mathcal F(E)\)
is locally free and commutes with base
change. In its relative Grassmannian of
\(c\)-planes impose the closed condition
that the tautological sections vanish
on \(E\); denote the resulting projective
scheme by \(\mathcal B\).
All its relevant central section spaces
are complete, by the Wronskian argument
above. The closed locus \(h^0\geq c+1\)
misses the central compactified Picard
fibre; properness permits shrinking the
base so that it is absent nearby.
On \(\mathcal B\) form
\(\mathcal P=\PP(\Sym^2\mathcal V)\).
The closure \(\mathcal Z\) of the actual
smooth-fibre relation incidence is
projective in \(\mathcal P\).
Evaluation at \(2d+1\) smooth sections
shows that every central point is an
actual relation on its partial normalization.
The correspondence between a nonfree
central sheaf and its line bundle there
has no extra gluing parameter: its
endomorphism algebra recovers that
partial normalization.

Choose \(h=\max(\Delta,0)\) sufficiently
general central hyperplanes from a
high power of a relatively ample line
bundle on \(\mathcal P\).
Every central \(k\)-th Gaussian stratum,
of dimension at most \(K_k-1\), is cut
to dimension at most \(K_k-1-h\), or
is empty. There are finitely many
components, and a general hyperplane
avoids zero-dimensional ones and
contains none of positive dimension.
The chosen sections lift over the full deformation base. Restrict the base
to an affine neighbourhood, let \(\mathcal I_0\) be the ideal of
its central fibre in \(\mathcal P\), and let \(\mathcal A\)
be the chosen relatively ample bundle. Relative Serre vanishing,
for a sufficiently large \(N\), gives
\[
 H^1(\mathcal P,\mathcal I_0\otimes\mathcal A^N)=0.
\]
The exact sequence for the central fibre therefore makes
\[
 H^0(\mathcal P,\mathcal A^N)\longrightarrow
 H^0(\mathcal P_0,\mathcal A_0^N)
\]
surjective. Choose this power before choosing the central cuts;
their lifts then exist before the smoothing coefficients are selected.

For each nonempty \(k\)-th stratum, put
\[
 \mathcal H_{<k}=\bigoplus_{1\leq j<k}\Pol_{2t-2-4j}.
\]
Over a central point of that stratum, the finite symbols lie in
one of two spaces: \((h_1,\ldots,h_{k-1})\in\mathcal H_{<k}\)
with \(h_k=\Gamma_k(q_0)\), or
\((h_1,\ldots,h_{k-1})\in\mathcal H_{<k}\setminus\{0\}\)
with \(h_k=0\). These are algebraic finite-dimensional spaces;
the first uses the regular Gaussian coefficient on each chart
where the relation and normalization frames have been fixed.
Use finitely many affine charts
to normalize the projective \(q_0\).
The number of added scalar parameters
in either model is at most
\[
 \sum_{j<k}\dim\Pol_{2t-2-4j}=K-K_k.
 \]
The ramification order, the fractional
value of \(D_*\), all point arcs, and
all Picard arcs introduce no further
finite parameters into their necessary
equation; the models already allow
every possible lower polynomial.
Lemma~\ref{lem:q1separated} bounds
each symbol incidence by
\[
 (K_k-1-h)+(K-K_k)+(2g-m_0)
   =2g+\Delta-1-h<2g.
\]
There are finitely many such models.
Choose \((A_i,B_i)\) outside the
closures of their images and with
all cubic discriminants nonzero.
The hyperplanes and their lifts are already fixed.

If \(\Delta\leq0\) and a generic
relation existed, projectivity would
specialize it, after finite extension,
to a primitive valued relation. Indeed a nonempty geometric generic
incidence contains a closed point over a finite extension of the
fraction field. The normalization of the base DVR in that extension
is a DVR, and the valuative criterion of properness extends the point.
A generator of its relation line can be divided by its largest common
uniformizer power, giving a primitive representative.
Equation~\eqref{eq:q1necessary} would
put its parameter tuple in an excluded
image, a contradiction.
If \(\Delta>0\) and the generic relation
space had dimension at least \(\Delta\),
it would meet the \(\Delta\) ample
hyperplanes. A projective variety of
dimension at least \(h\) meets any
\(h\) effective hyperplanes of a
very ample system. A closed point in this intersection is defined
over a finite extension. The same DVR argument specializes it,
with all hyperplane equations preserved, and again contradicts
the excluded images.
This proves \eqref{eq:q1main} on a
geometric generic smooth fibre.
The relation scheme is projective
over the smooth moduli locus where
all series are complete. Upper
semicontinuity of fibre dimension
therefore gives a nonempty open
subset of \(\mathcal M_g\) with the
same bound. Irreducibility of
\(\mathcal M_g\) gives the asserted
general-curve statement.
The construction is invariant under rigidification, so these open
conditions descend from local universal families to smooth moduli.

On a constant-\(\kappa\) stratum the
relation fibre is \(\PP^{\kappa-1}\),
so \eqref{eq:q1stratum} follows.
The rank difference is
\[
 \dim\Sym^2H^0(L)-h^0(L^2)=\Delta-\rho.
\]
For \(\Delta\geq0\), the projective
bound gives \(\dim\ker\mu_{2,L}\leq\Delta\),
including zero when \(\Delta=0\).
Rank-nullity gives \(b_2(L)\leq\rho\).
All \(L\) are very ample in the
original range, and
\(\rho\leq c-4<c-3\).
Theorem~\ref{thm:maincokernel} now
gives all the higher surjections.
The empty-incidence assertion for
\(\Delta\leq0\) is immediate.
\end{proof}

\begin{remark}\label{rem:q1scope}
When \(0<\Delta\leq\rho\), the estimate gives
the expected upper dimension \(\Delta-1\)
for the failure-of-injectivity locus.
Nonemptiness and the ordinary determinantal lower bound then give
equality. In the strict surjective range \(\Delta>\rho\), it gives
\(\dim\{L:b_2(L)>0\}\leq\rho-1\):
there failure means
\(\kappa\geq\Delta-\rho+1\).
The conjectural dimension is \(2\rho-\Delta-1\), which is
smaller by \(\Delta-\rho\).
\end{remark}

\begin{corollary}\label{cor:q1consequences}
Use the notation of Theorem~\ref{thm:q1}. If \(\Delta\geq0\),
let \(E_e\) be the locus where the rank of \(\mu_{2,L}\) falls
at least \(e\geq1\) below its maximum possible value. Then
\begin{equation}\label{eq:q1excess}
 \dim E_e\leq\min\{\Delta,\rho\}-e.
\end{equation}
In particular, on the strictly surjective side \(\Delta>\rho\),
\[
 \dim\{L:b_2(L)\geq e\}\leq\rho-e.
\]
Moreover:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item if \(c\geq2s+1\), all \(\mu_{m,L}\), \(m\geq3\), are
 surjective;
 \item if \(c=2s\), \(s\geq3\), and \(\rho\leq s-2\), the
 same conclusion holds;
 \item if \(c=2s\), \(s\geq3\), and \(\rho=s-1\), then
 \(b_3(L)\leq3\), and all \(\mu_{m,L}\), \(m\geq4\), are
 surjective.
\end{enumerate}
All assertions hold for every \(L\in W_d^{c-1}(C)\).
\end{corollary}
\begin{proof}
Riemann--Roch and Lemma~\ref{lem:petricohomology} give
\[
 \dim\Sym^2H^0(L)-h^0(L^2)=\Delta-\rho,
 \qquad b_2(L)=\dim\ker\mu_{2,L}-\Delta+\rho.
\]
Thus \(E_e\) is a finite union of kernel strata with
\(\kappa\geq\max\{0,\Delta-\rho\}+e\).
Applying \eqref{eq:q1stratum} to each stratum gives
\[
 \dim E_e\leq
 \Delta-\max\{0,\Delta-\rho\}-e,
\]
which is \eqref{eq:q1excess}. If \(c\geq2s+1\), then
\(t=c-s\geq s+1\), so \(\Delta\geq0\). Theorem~\ref{thm:q1}
gives \(b_2\leq\rho\leq c-4\), and
Theorem~\ref{thm:maincokernel} applies.
If \(c=2s\), then \(t=s\) and \(\Delta=1-s<0\).
The quadratic map is injective, hence \(b_2=\rho+s-1\).
For \(\rho\leq s-2\) this is at most \(c-3\); for
\(\rho=s-1\) it is \(c-2\). Apply the two alternatives of
Theorem~\ref{thm:maincokernel}.
\end{proof}

\section{A positive virtual intersection on the injective side}
\label{sec:haar}
All Chern classes and pushforwards in this section lie in rational
cohomology. We express the injective-side Schur coefficient of
Cotterill--Alonso Gonzalo--Zhang \cite[Section~5.2.2]{CAGZ} as a
centered Haar moment and prove its positivity. In the resulting band,
Lian \cite[Corollary~4.4.2 and Proposition~4.4.1]{Lian} gives an
expected-dimensional failure component through a point with a
one-dimensional kernel.

\subsection{The parameter band and the intersection}
Set
\[
 B=\binom{c+1}{2},\qquad T=2d+1-g,\qquad N=T-B+1.
\]
Consider the original range with \(B\leq T\) and nonnegative
expected dimension \(\rho-N\).
Since \(d=r(s+1)+\rho\), direct subtraction gives
\[
 \Delta=\frac{(r-1)(r-2s)}2,\qquad B-T=\Delta-\rho.
\]
The assumptions are equivalent to
\(1\leq\Delta\leq\rho\leq r-3\). Thus
\[
 0<r-2s\leq\frac{2(r-3)}{r-1}<2.
\]
The positive integer \(r-2s\) is one, so the complete band is
\begin{equation}\label{eq:injectiveband}
 r=2s+1,\qquad c=2s+2,\qquad
 s\leq\rho\leq2s-2,\qquad s\geq2.
\end{equation}
Here \(N=\rho-s+1\), \(1\leq N\leq s-1\), and
\(\rho-N=s-1\). Equality \(B=T\), corresponding to \(N=1\),
is included.

Let \(W=W_d^r(C)\) on a general curve in this band. Write
\(\pi\colon C\times\Pic^d(C)\longrightarrow\Pic^d(C)\)
for the projection, and normalize the Poincar\'e line bundle
\(\mathcal L\) at a fixed point of \(C\).
Completeness follows from
\(\rho(g,r+1,d)=\rho-(c+s+1)<0\).
Thus \(W\) is smooth of dimension \(\rho\), with the rank-\(c\)
section bundle \(\mathcal V\). Since \(d-g=s+1>0\),
\(R^1\pi_*\mathcal L^2=0\), and
\(\mathcal F=\pi_*\mathcal L^2\) is a vector bundle of rank \(T\)
on the whole Picard variety. Write \(\theta\) for the principal
polarization class, normalized by \(\int_{\Pic^d(C)}\theta^g=g!\).
We use the same notation for the restrictions of \(\mathcal F\)
and \(\theta\) to \(W\). The intersection below evaluates a
Chern class of the virtual bundle
\(\mathcal F-\Sym^2\mathcal V\) on \(W\).

\begin{theorem}\label{thm:haar}
In \eqref{eq:injectiveband}, set \(A=c+s\) and
\(K_{c,s}=\prod_{j=0}^{c-1}j!/(j+s)!\).
Let \(U\) be Haar-distributed in the unitary group \(U(A)\),
let \(C_0\) be its upper-left \(c\times c\) block, and put
\[
 X=2\left\|\frac{C_0+C_0^{\mathsf T}}2\right\|_F^2.
\]
Here \(^{\mathsf T}\) denotes ordinary transpose, \(^{*}\)
denotes Hermitian transpose, and
\(\|M\|_F^2=\operatorname{Tr}(MM^*)\) is the squared
Hermitian Frobenius norm. Then
\begin{equation}\label{eq:haarintersection}
 \int_W c_N(\mathcal F-\Sym^2\mathcal V)\theta^{\rho-N}
 =\frac{g!K_{c,s}}{N!}\,\mathbb E(X-4)^N>0.
\end{equation}
Consequently the locus where \(\mu_{2,L}\) is not injective
is nonempty, and every one of its irreducible components has
dimension at least \(s-1\).
\end{theorem}

\subsection{The Schur intersection coefficient}
We calculate the Chern class
\(c(\mathcal F-\Sym^2\mathcal V)
=c(\mathcal F)c(\Sym^2\mathcal V)^{-1}\).
For a partition \(\lambda\), write
\(|\lambda|=\sum_i\lambda_i\) for its size,
\(\ell(\lambda)=\#\{i:\lambda_i>0\}\) for its length,
and \(s_\lambda\) for its Schur polynomial.
The hook length of a box \((i,j)\) in its diagram is
\(\operatorname{hook}(i,j)=\lambda_i-j+\lambda'_j-i+1\),
where \(\lambda'\) is the conjugate partition. Put
\[
 (A)_\lambda=\prod_{(i,j)\in\lambda}(A+j-i),\qquad
 h_\lambda=\prod_{\Box\in\lambda}\operatorname{hook}(\Box).
\]
The hook and Weyl formulas give
\(s_\lambda(1^c)=(c)_\lambda/h_\lambda\).
All sums below are interpreted one homogeneous degree at a time;
partitions of length at most \(c\) are padded with zero parts
when indexed by \(1,\ldots,c\).
Define \(\psi_\lambda\) by
\begin{equation}\label{eq:psidefinition}
 \prod_{i\leq j}(1-x_i-x_j)^{-1}
 =\sum_{\ell(\lambda)\leq c}\psi_\lambda s_\lambda(x).
\end{equation}
With \(x_i\) the roots of \(\mathcal V^*\), this product equals
\(c(\Sym^2\mathcal V)^{-1}\).

The Grothendieck--Riemann--Roch calculation is as follows.
Write \(c_1(\mathcal L)=d\eta+\gamma\), where \(\eta\) is the
point class on \(C\), \(\pi_*(\gamma^2)=-2\theta\), and
\(\eta^2=\eta\gamma=0\).
In the Grothendieck group, \(\pi_!=R^0\pi_*-R^1\pi_*\).
Multiplication by \(\operatorname{td}(C)=1+(1-g)\eta\)
and integration along \(C\) give
\[
 \operatorname{ch}(\pi_!\mathcal L^k)
 =kd+1-g-k^2\theta.
\]
Indeed the only terms of degree two along \(C\) are
\((kd+1-g)\eta\) and \(k^2\gamma^2/2\).
For \(k=2\), higher direct images vanish, and the relation
between Chern character and total Chern class gives
\begin{equation}\label{eq:chernF}
 c(\mathcal F)=\exp(-4\theta).
\end{equation}
Choose a reduced effective divisor \(D_0\) of sufficiently large
degree \(h\). The same calculation for
\(\mathcal E=\pi_*(\mathcal L(D_0))\) gives
\(\operatorname{ch}(\mathcal E)=a-\theta\), where
\(a=d+h+1-g\) is its rank.

Let \(q\colon\Gr(c,\mathcal E)\longrightarrow\Pic^d(C)\)
be the Grassmann projection, and let \(\mathcal S\) be the
tautological rank-\(c\) subbundle. The evaluation homomorphism
\[
 \mathcal S\longrightarrow
 q^*\pi_*(\mathcal L(D_0)|_{D_0})
\]
has zero scheme \(G_d^r(C)\simeq W\), with
\(\mathcal S|_W=\mathcal V\).
Its target is rationally Chern-trivial of rank \(h\), since
the summands corresponding to the points of \(D_0\) are
algebraically trivial line bundles on \(\Pic^d(C)\).
The dimension of \(W\) gives the expected codimension \(ch\)
for this zero locus. Hence its class is
\(s_{(h^c)}(\mathcal S^*)\), where \((h^c)\) is the rectangle
with \(c\) parts equal to \(h\).
Multiplication by this class adds \((h^c)\) to the partition
index. The Grassmann Gysin formula, using \(a-c=h-s\), yields
\begin{equation}\label{eq:schurpush}
 q_*\bigl(s_\lambda(\mathcal S^*)[W]\bigr)
 =s_{\lambda+(s^c)}(\mathcal E^*)
 =\det\left[\frac1{(\lambda_i+s-i+j)!}\right]_{i,j=1}^c
       \theta^{cs+|\lambda|}.
\end{equation}
Here \(1/k!=0\) for \(k<0\).
The complete symmetric classes of \(\mathcal E^*\) are
\(\theta^k/k!\), since their generating series is
\(\exp(\theta t)\); this explains the determinant and its sign.
These intersection formulas are also given with the
Brill--Noether normalization in \cite[Lemmas 3.18--3.19]{CAGZ}.

The determinant itself is explicit. Put
\(I_j=\lambda_{c-j+1}+j-1\). Reverse both rows and columns
in \eqref{eq:schurpush}, multiply row \(j\) by
\((I_j+s)!\), and use the monic falling-factorial polynomials
of degrees \(0,\ldots,c-1\). Their determinant is the Vandermonde,
so the coefficient in \eqref{eq:schurpush} is
\begin{equation}\label{eq:vandermondecoefficient}
 \frac{\prod_{j<k}(I_k-I_j)}{\prod_j(I_j+s)!}
 =K_{c,s}\frac{s_\lambda(1^c)}{(c+s)_\lambda}.
\end{equation}
For the last equality, divide by the value at \(\lambda=0\).
The numerator quotient is the Weyl dimension \(s_\lambda(1^c)\);
the factorial quotient is
\(\prod_i(A-i)!/(A-i+\lambda_i)!=(A)_\lambda^{-1}\).
Combining \eqref{eq:psidefinition}--\eqref{eq:vandermondecoefficient}
gives
\begin{equation}\label{eq:intersectioncoefficient}
 \int_W c_N(\mathcal F-\Sym^2\mathcal V)\theta^{\rho-N}
 =g!K_{c,s}[t^N]e^{-4t}
   \sum_{\ell(\lambda)\leq c}
   \frac{\psi_\lambda s_\lambda(1^c)}{(A)_\lambda}t^{|\lambda|}.
\end{equation}
This is the injective-side Schur coefficient of
\cite[Section~5.2.2]{CAGZ}: in their notation, the integral is
\(g!\,S'(g,r,d)\).

\subsection{A finite-degree Gaussian and Haar calculation}
Let \(Z\) be a complex symmetric \(c\times c\) matrix whose
independent upper-triangular entries are centered circular complex
Gaussians, with variance two on the diagonal and one off the
diagonal. In the orthonormal basis
\[
 E_{ii},\qquad (E_{ij}+E_{ji})/\sqrt2\quad(i<j),
\]
all coordinates have variance two. Here \(E_{ij}\) denotes
the matrix unit with its sole nonzero entry equal to one in
position \((i,j)\). The density is proportional to
\(\exp(-\|Z\|_F^2/2)\), so its law is invariant under
unitary congruence \(Z\mapsto VZV^{\mathsf T}\).
Consequently \(H=ZZ^*\) is invariant under unitary conjugation.
For \(D=\operatorname{diag}(x_1,\ldots,x_c)\) near zero,
independence gives
\begin{equation}\label{eq:gaussianmgf}
 \mathbb E e^{\operatorname{Tr}(DH)}
 =\prod_i(1-2x_i)^{-1}
  \prod_{i<j}(1-x_i-x_j)^{-1}.
\end{equation}

We recall the two representation identities used in the
calculation. For \(k\geq0\), Schur--Weyl duality gives
\[
 (\operatorname{Tr}M)^k
 =\sum_{\lambda\vdash k}f^\lambda s_\lambda(M),
 \qquad f^\lambda=k!/h_\lambda,
\]
where \(\lambda\vdash k\) means \(|\lambda|=k\), and partitions
longer than the size of \(M\) are omitted.
Schur orthogonality for matrix coefficients of the irreducible
unitary representations gives, for a fixed \(A\times A\) matrix
\(M\) and partitions of length at most \(A\),
\begin{equation}\label{eq:schurorthogonality}
 \int_{U(A)}s_\lambda(MU)\overline{s_\mu(MU)}\,dU
 =\delta_{\lambda\mu}
   \frac{s_\lambda(MM^*)}{s_\lambda(1^A)}.
\end{equation}
To see the normalization, write \(s_\lambda(MU)\) as
\(\operatorname{Tr}(\rho_\lambda(M)\rho_\lambda(U))\), using
the polynomial Schur representation \(\rho_\lambda\).
The integral of a product of two matrix coefficients is zero
between distinct irreducible representations and is
\(\delta_{ik}\delta_{jl}/\dim\rho_\lambda\) within one.
Summing the coefficients leaves
\(\operatorname{Tr}(\rho_\lambda(M)\rho_\lambda(M)^*)/
\dim\rho_\lambda\), which is exactly the right side.
Likewise averaging one character under conjugation gives
\[
 \int_{U(c)}s_\lambda(DVHV^*)\,dV
 =\frac{s_\lambda(D)s_\lambda(H)}{s_\lambda(1^c)}.
\]
Applying this identity to the degree-\(k\) exponential term gives
\[
 \frac1{k!}\mathbb E(\operatorname{Tr}(DH))^k
 =\sum_{\substack{\lambda\vdash k\\\ell(\lambda)\leq c}}
   \frac{\mathbb E s_\lambda(H)}{h_\lambda s_\lambda(1^c)}
   s_\lambda(D).
\]
Comparison of \eqref{eq:gaussianmgf} with
\eqref{eq:psidefinition} therefore gives
\begin{equation}\label{eq:gaussianschur}
 \mathbb E s_\lambda(ZZ^*)=(c)_\lambda\psi_\lambda.
\end{equation}
Each comparison involves finitely many partitions in a fixed degree.

Independently choose \(U\in U(A)\), embed \(Z\) in its upper-left
block as \(\widetilde Z\), and put
\(Y=\operatorname{Tr}(\widetilde ZU)=\operatorname{Tr}(ZC_0)\).
Conditional on \(U\), \(Y\) is a centered circular Gaussian
with variance
\[
 2\sum_i|(C_0)_{ii}|^2
  +\sum_{i<j}|(C_0)_{ij}+(C_0)_{ji}|^2=X.
\]
Hence \(\mathbb E_Z|Y|^{2k}=k!X^k\).
On the other hand, Schur--Weyl duality followed by
\eqref{eq:schurorthogonality} gives
\[
 \frac{\mathbb E_U|Y|^{2k}}{(k!)^2}
 =\sum_{\substack{\lambda\vdash k\\\ell(\lambda)\leq c}}
   \frac{s_\lambda(ZZ^*)}{h_\lambda^2s_\lambda(1^A)}
 =\sum_{\substack{\lambda\vdash k\\\ell(\lambda)\leq c}}
   \frac{s_\lambda(ZZ^*)}{(A)_\lambda h_\lambda}.
\]
Partitions of length greater than \(c\) contribute zero.
Taking expectation in \(Z\) and using
\eqref{eq:gaussianschur}, we obtain the exact identity
\begin{equation}\label{eq:haarmoments}
 \frac{\mathbb EX^k}{k!}
 =\sum_{\substack{\lambda\vdash k\\\ell(\lambda)\leq c}}
   \frac{\psi_\lambda s_\lambda(1^c)}{(A)_\lambda}.
\end{equation}
Equation~\eqref{eq:haarmoments} gives the coefficients in
\eqref{eq:intersectioncoefficient}. Since \(0\leq X\leq2c\),
the resulting series is \(\mathbb E e^{tX}\).
Multiplication by \(e^{-4t}\) proves the equality in
\eqref{eq:haarintersection}.

\subsection{Strict positivity and dimension}
The first Haar moment satisfies
\(\mathbb E U_{ij}\overline{U_{kl}}=\delta_{ik}\delta_{jl}/A\).
In the displayed expression for \(X\), the diagonal terms
contribute \(2c/A\), and the off-diagonal terms contribute
\(c(c-1)/A\). Thus
\begin{equation}\label{eq:meanX}
 \mathbb EX=\frac{c(c+1)}A.
\end{equation}
For an odd positive integer \(N\) and \(x\geq0\), put
\(y=(x-4)/4\geq-1\). On \(y\geq0\), convexity gives
\(y^N\geq Ny-(N-1)\). On \(-1\leq y\leq0\),
\(y^N\geq y\geq Ny-(N-1)\). Consequently
\begin{equation}\label{eq:oddmomentbound}
 (x-4)^N\geq N4^{N-1}x-(2N-1)4^N.
\end{equation}
It follows that the odd moment is strictly positive whenever
\(\mathbb EX>8-4/N\).
For even \(N\geq2\), a zero even moment would force \(X=4\)
almost surely, and is impossible if \(\mathbb EX\ne4\).

In \eqref{eq:injectiveband}, the mean is
\(\mathbb EX=(2s+2)(2s+3)/(3s+2)\). Direct arithmetic yields
\[
 \mathbb EX-\left(8-\frac4{s-1}\right)
 =\frac{4s^3-18s^2+16s+18}{(3s+2)(s-1)}.
\]
The numerator is \(10\) when \(s=2\); when \(s\geq3\) it equals
\[
 (s-3)(4s^2-6s-2)+12>0.
\]
Thus \(\mathbb EX>4\), and for every odd \(N\leq s-1\),
\(\mathbb EX>8-4/(s-1)\geq8-4/N\).
Both parity cases give the strict inequality in
\eqref{eq:haarintersection}.

If \(\Sym^2\mathcal V\to\mathcal F\) were injective on every
fiber, its cokernel would be a vector bundle of rank \(N-1\),
so \(c_N(\mathcal F-\Sym^2\mathcal V)\) would vanish.
This contradicts \eqref{eq:haarintersection}; hence the
degeneracy locus is nonempty. The maximal-minor height theorem
bounds the codimension of each component by \(T-B+1=N\)
(\cite[Chapter 2]{BV}), giving dimension at least
\(\rho-N=s-1\). This proves Theorem~\ref{thm:haar}.

\subsection{Low-degree moments}
The first two moments can be written explicitly.
For \(p_j=\sum_i x_i^j\), the first two homogeneous terms of
\eqref{eq:psidefinition} are
\[
 (c+1)p_1,\qquad
 \frac12\bigl((c^2+2c+2)p_1^2+(c+2)p_2\bigr).
\]
Using \(p_1^2=s_{(2)}+s_{(1,1)}\) and
\(p_2=s_{(2)}-s_{(1,1)}\), we obtain
\[
 \psi_{(1)}=c+1,\qquad
 \psi_{(2)}=\frac{c^2+3c+4}{2},\qquad
 \psi_{(1,1)}=\frac{c(c+1)}2.
\]
Equation~\eqref{eq:haarmoments} gives
\begin{align*}
 \mathbb EX^2
 &=\frac{c(c+1)(c^2+3c+4)}{2A(A+1)}
   +\frac{c^2(c^2-1)}{2A(A-1)}\\
 &=\frac{c(c+1)((c^2+c+2)A-2(c+1))}{A(A^2-1)}.
\end{align*}
Thus \(R_1=\mathbb EX-4\) and
\(R_2=(\mathbb EX^2-8\mathbb EX+16)/2\), where
\(R_N=\mathbb E(X-4)^N/N!\).
All values in the following table are exact:
\[
\begin{array}{c|c|c|c|c|c}
 c&s&\mathbb EX&\mathbb EX^2&R_1&R_2\\ \hline
 6&2&21/4&169/6&5/4&13/12\\
 8&3&72/11&2388/55&28/11&194/55\\
 10&4&55/7&17006/273&27/7&301/39
\end{array}
\]
For \(c=6,s=2\), the entry \(R_2\) is a moment calculation
outside the geometric band \(N\leq1\).
For the first geometric case, \(s=2,\rho=2\),
\((g,r,d)=(14,5,17)\), \(N=1\), and
\[
 K_{6,2}
 =\frac1{(1\cdot2)(2\cdot3)(3\cdot4)(4\cdot5)(5\cdot6)(6\cdot7)}
 =\frac1{6!\,7!}.
\]
The exact virtual degree is therefore
\[
 14!\,K_{6,2}\,R_1
 =\frac{14!}{6!\,7!}\cdot\frac54
 =24024\cdot\frac54=30030.
\]

\begin{proof}[Proof of Corollary~\ref{cor:injectivesmrc}]
The original range implies \(r\geq3\) and
\(0\leq\rho\leq r-3\). With
\(\Delta=(r-1)(r-2s)/2\), direct subtraction gives
\[
 \binom{r+2}{2}-(2d+1-g)=\Delta-\rho.
\]
Thus the injective-side hypothesis is \(\Delta\leq\rho\), and
the expected failure dimension is \(\Delta-1\).
If \(s\leq1\), then
\[
 \Delta\geq\frac{(r-1)(r-2)}2>r-3\geq\rho,
\]
a contradiction. Hence \(s\geq2\). Set \(t=c-s\).
If \(t\leq2\), then \(d=g+t-1\leq g+1\), and
Theorem~\ref{thm:coarse} gives injectivity for all \(L\).
Here \(r-2s=t-s-1<0\), so the expected dimension is negative.
If \(t\geq3\), the hypotheses of Theorem~\ref{thm:q1} hold,
and its parameter agrees with the above \(\Delta\), since
\[
 \binom{t-1}{2}-\binom{s}{2}
 =\frac{(t+s-2)(t-s-1)}2
 =\frac{(r-1)(r-2s)}2.
\]
When \(\Delta\leq0\), that theorem makes the relation
incidence empty.

When \(\Delta\geq1\), the inequalities
\(1\leq\Delta\leq\rho\leq r-3\) imply
\[
 0<r-2s\leq\frac{2(r-3)}{r-1}<2.
\]
Therefore \(r=2s+1\), \(c=2s+2\), and \(\Delta=s\).
Together with \(g=cs+\rho\) and \(d=g+c-s-1\), these
identities give exactly the band in the corollary, with expected
dimension \(s-1\). Theorem~\ref{thm:haar} makes the failure
locus nonempty and gives dimension at least \(s-1\) for
each irreducible component. On a dense open subset of such a
component, the kernel dimension is a constant \(\kappa\geq1\).
Theorem~\ref{thm:q1} bounds its dimension by \(s-\kappa\).
Consequently \(\kappa=1\), and the component has dimension
exactly \(s-1\). Finally \(\Delta=s>0\), so the higher-degree
surjectivity follows from Theorem~\ref{thm:q1}.
\end{proof}

\section{Subline bundles of quadratic obstruction extensions}
\label{sec:canonical}
The following proposition describes saturated subline bundles of
canonical extensions arising from quadratic cokernel classes.

\begin{proposition}\label{prop:canonical}
Let \(C\) be general, \(c\geq5\), \(s=g-d+c-1\geq2\), and
\(0\leq\rho=g-cs\leq c-4\). Let \(L\) be a line bundle of
degree \(d\) with \(h^0(L)=c\), and let
\(0\ne\epsilon\in Q_2(L)^*\). The associated extension
\begin{equation}\label{eq:canonicalextension}
 0\longrightarrow M=K_CL^{-1}\longrightarrow E
 \longrightarrow L\longrightarrow0
\end{equation}
has \(\det E=K_C\) and \(h^0(E)=c+s\).
Every saturated line subbundle \(A\subset E\), different from \(M\),
satisfies \(h^0(A)\leq2\). More precisely:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item if \(h^0(A)=2\), then \(A=L(-D)\), where
 \[
  2c-4\leq\deg D\leq2c-4+\rho;
 \]
 \item if \(h^0(A)=1\), then \(\deg A\leq d-2c+2\);
 \item if \(h^0(A)=0\), then \(\deg A\leq d-2c\).
\end{enumerate}
If \(s\geq3\), \(M\) is the unique line subbundle of maximal degree.
\end{proposition}

\begin{proof}
Serre duality identifies \(Q_2(L)^*\) with the extension classes for
which the connecting map \(H^0(L)\to H^1(M)\) is zero:
its pairing on two sections is \((v,w)\mapsto\epsilon(vw)\).
Thus all sections of \(L\) lift and \(h^0(E)=c+h^0(M)=c+s\).
An \(A\ne M\) maps nontrivially to \(L\). The image is \(L(-D)\)
for an effective divisor \(D\), and the induced map identifies
\(A\simeq L(-D)\). If \(D=0\), it splits the extension, contrary to
\(\epsilon\ne0\); hence \(D>0\).

Put \(\ell=\deg D\) and \(q=c-h^0(A)\). Since \(L\) is globally
generated, \(q\geq1\). The determinant sequence is
\[
 0\longrightarrow A\longrightarrow E
 \longrightarrow K_CA^{-1}\longrightarrow0.
\]
Riemann--Roch gives
\[
 h^0(K_CA^{-1})
 =h^0(A)-\deg A-1+g
 =s+\ell-q.
\]
Consequently
\[
 c+s=h^0(E)
 \leq h^0(A)+h^0(K_CA^{-1})
 =c+s+\ell-2q,
\]
so \(\ell\geq2q\).
For \(1\leq q\leq c-3\), the secant cost is bounded below by
\[
 F_c(\ell,q)\geq F_c(2q,q)=q(c-q-2)\geq c-3.
\]
The last inequality follows either by concavity in \(q\), or from
the equal endpoint values at \(q=1,c-3\).
This contradicts \(F_c(\ell,q)\leq\rho\leq c-4\).
Thus \(q\geq c-2\), proving \(h^0(A)\leq2\).

If \(q=c-2\), the secant inequality is
\[
 \ell-2c+4=F_c(\ell,c-2)\leq\rho,
\]
and the lower bound \(\ell\geq2c-4\) gives (i).
For \(q=c-1,c\), the inequality \(\ell\geq2q\) gives (ii) and (iii).
Finally,
\[
 \deg M=2g-2-d=d-2c+2s,
 \qquad
 \deg A\leq d-2c+4
\]
for every other saturated \(A\). If \(s\geq3\), the first degree is
strictly larger. A nonsaturated subline has no larger degree than
its saturation, so the assertion follows for all line subbundles.
\end{proof}

\section{Rank-three relations and their support divisors}
\label{sec:rankthree}
The rank of \(q\in\Sym^2V\) means the rank of its symmetric matrix,
equivalently the rank of \(V^*\to V\) induced by contraction.
Its image is the \emph{support} \(S(q)\subseteq V\).
The common divisor of the sections in \(S(q)\) need not be a common
divisor of the larger space \(V\).

\begin{proposition}[Square-pencil description]\label{prop:rankthree}
Let \(C\) be a smooth integral curve, \(V\subseteq H^0(L)\), and let
\([q]\) be a projective rank-three element of
\(\ker\mu_{2,V}\). There are an effective divisor \(F\),
a line bundle \(A\), and a base-point-free pencil
\(W\subseteq H^0(A)\) such that
\begin{equation}\label{eq:squarepencil}
 L\simeq A^2(F),\qquad
 S(q)=t_F\Sym^2W\subseteq V.
\end{equation}
Here \(t_F\) is the canonical section of \(\OO_C(F)\).
The divisor \(F\) and the pencil \((A,W)\) are determined by \([q]\)
up to their usual isomorphisms. Conversely, every such datum with
\(t_F\Sym^2W\subseteq V\) gives one projective rank-three relation.
\end{proposition}

\begin{proof}
Over \(\CC\), a rank-three symmetric form has a basis \(u,v,w\)
of its support in which
\[
 q=uw-v^2.
\]
The equation \(\mu_{2,V}(q)=0\) says \(uw=v^2\) as sections of \(L^2\).
Let \(F\) be the common zero divisor of \(u,v,w\). Dividing these
sections by \(t_F\) gives a base-point-free three-dimensional space
in \(H^0(L(-F))\). Its morphism \(C\to\PP^2\) has image in the smooth
conic \(UW-V^2=0\). The map is nonconstant: a constant image would
make the three sections linearly dependent. Identifying the conic
with \(\PP^1\) by
\([x:y]\mapsto[x^2:xy:y^2]\), let \(A\) be the pullback of
\(\OO_{\PP^1}(1)\), and \(W\) the pullback of its two sections.
Then \(W\) generates \(A\) and \(L(-F)=A^2\).
The support, its fixed divisor, and its morphism to the conic are
determined by \(q\); changing the identification of the conic with
\(\PP^1\) only changes a basis of the same pencil.

Conversely choose a basis \(x,y\) of \(W\). The nonconstant function
\(x/y\) has no nonzero polynomial relation over \(\CC\), so
\(x^2,xy,y^2\) are independent. The identity
\[
 (t_Fx^2)(t_Fy^2)-(t_Fxy)^2=0
\]
has rank three and support \(t_F\Sym^2W\). The only quadratic
relation among these three coordinates is the equation of the
conic, proving uniqueness of its projective class.
\end{proof}

\begin{theorem}\label{thm:rankthreeincidence}
Let \(g\geq2\), \(r\geq3\), and \(d\) be integers, and let
\(C\) be a sufficiently general curve of genus \(g\).
Set \(\sigma=d-g-r\), and let
\[
 \mathcal I^3_{d,r}(C)=
 \left\{((L,V),[q]):(L,V)\in G_d^r(C),\
 [q]\in\PP\ker\mu_{2,V},\ \rk(q)=3\right\}.
\]
This incidence is empty if \(\sigma<0\).
If \(\sigma\geq0\), it is nonempty, and
\begin{equation}\label{eq:rankthreedimension}
 \dim\mathcal I^3_{d,r}(C)=(r-1)(\sigma+1)-1.
\end{equation}
The formula holds for both parities of \(d\) and counts pairs
consisting of a linear series and a specified projective quadric.
\end{theorem}

\begin{proof}
For a pencil \((A,W)\) from Proposition~\ref{prop:rankthree},
the base-point-free pencil trick and Petri injectivity give
\(H^0(K_CA^{-2})=0\). One can also see this directly: if
\(0\ne z\in H^0(K_CA^{-2})\) and \(x,y\) are independent sections
of \(A\), then \(x\otimes zy-y\otimes zx\) is a nonzero element
of the Petri kernel. Since \(L=A^2(F)\), it follows that
\(H^1(L)=0\). Therefore \(h^0(L)=d-g+1=r+\sigma+1\).
The existence of \(V\) forces \(\sigma\geq0\).

Fix \(a=\deg A\) and \(f=\deg F=d-2a\geq0\).
The open variety \(G_a^{1,\mathrm{bpf}}(C)\) of base-point-free
pencils, if nonempty, is smooth of dimension
\(\rho(g,1,a)=2a-g-2\). Together with \(F\in C^{(f)}\) it has
dimension \(d-g-2\). For every point of this parameter space,
\(h^0(A^2(F))=d-g+1\) is constant. Locally on the parameter
space, these sections form a vector bundle, with a rank-three
subbundle \(t_F\Sym^2W\). The choices of \(V\) containing this
subbundle form the relative Grassmannian
\[
 \Gr\bigl(r-2,H^0(A^2(F))/(t_F\Sym^2W)\bigr)
\]
of dimension \((r-2)\sigma\). The total dimension is
\[
 (2a-g-2)+f+(r-2)\sigma
 =d-g-2+(r-2)\sigma
 =(r-1)(\sigma+1)-1.
\]
Proposition~\ref{prop:rankthree} shows that the map from this
parameter space to the incidence has a single geometric point
in every fibre over its image. Thus it preserves dimension.
There are only finitely many possible \(a\), and every incidence
point occurs in one of these strata; all nonempty strata have
the displayed dimension.

For nonemptiness, a general curve has a base-point-free pencil
of degree \(a_0=\lfloor(g+3)/2\rfloor\), by Brill--Noether theory.
Since \(r\geq3\) and \(\sigma\geq0\),
\[
 d\geq g+3\geq2a_0.
\]
Choose \(F\) of degree \(d-2a_0\), and then any
\((r+1)\)-dimensional \(V\) containing \(t_F\Sym^2W\).
Such a \(V\) exists because \(h^0(A^2(F))=r+\sigma+1\).
\end{proof}

\begin{example}\label{ex:rankthree}
Let \(C\) be a general genus-five curve, \(A\) a base-point-free
degree-four pencil, and \(p\in C\). Put \(L=A^2(p)\).
Petri injectivity gives \(h^1(A^2)=0\), so \(h^0(A^2)=4\),
\(h^1(L)=0\), and \(h^0(L)=5\). The complete series \(L\) is
globally generated: the subsystem \(A^2\) generates away from
\(p\), and the one-dimensional increase of \(h^0\) supplies a
section not vanishing at \(p\). If \(x,y\) generate \(A\), the
three sections \(t_px^2,t_pxy,t_py^2\) have the rank-three relation
\[
 (t_px^2)(t_py^2)-(t_pxy)^2=0,\qquad
 \det
 \begin{pmatrix}
 0&0&1/2\\
 0&-1&0\\
 1/2&0&0
 \end{pmatrix}
 =\frac14.
\]
Here \(d=9\), \(r=4\), and \(\sigma=0\), despite \(d\) being odd.
The point \(p\) is fixed in the support of this relation and is
not a base point of \(H^0(L)\).
The square-pencil construction permits the fixed divisor \(F=p\)
on the support. This gives a counterexample to the odd-degree
emptiness assertion in \cite[v1, Theorem 3.2]{Robu}.
For this example,
\(\rho(5,4,9)=5>r-3=1\).
\end{example}

\begin{corollary}\label{cor:speciallowrank}
Let \(C\) be a Petri curve and \(L\) a special line bundle of
degree \(d\). Every nonzero quadratic relation has rank at least
four. If \(c=h^0(L)\geq3\), then
\begin{equation}\label{eq:specialkernel}
 \dim\ker\mu_{2,L}\leq\binom{c-2}{2},
 \qquad
 \rk\mu_{2,L}\geq3c-3.
\end{equation}
If, in addition, \(C\) is general, with \(c\geq3\) and
\(s=h^1(L)\geq1\), put \(\rho=g-cs\). Then
\begin{equation}\label{eq:specialcoker}
 b_2(L)\leq 2d-g-3c+4=(c-2)(s-1)+\rho.
\end{equation}
\end{corollary}

\begin{proof}
A rank-one or rank-two symmetric quadric factors into one or two
linear factors over \(\CC\). Their product cannot vanish as a
section on an integral curve unless one factor is zero.
A rank-three relation would give \(L=A^2(F)\), and hence
\[
 H^0(K_CL^{-1})=H^0(K_CA^{-2}(-F))
 \subseteq H^0(K_CA^{-2})=0,
\]
contradicting speciality.

In \(\PP(\Sym^2\CC^c)\), the variety of forms of rank at most
three has dimension \(3(c-3)+5=3c-4\): choose a
three-dimensional support and then a projective symmetric form
on it. If the kernel has dimension \(\kappa>0\), its projective
space of dimension \(\kappa-1\) is disjoint from this variety.
The projective dimension theorem therefore gives
\[
 (\kappa-1)+(3c-4)
 <\binom{c+1}{2}-1,
\]
or \(\kappa\leq\binom{c-2}{2}\).
The case \(\kappa=0\) is immediate. Subtracting from
\(\dim\Sym^2H^0(L)=\binom{c+1}{2}\) gives the rank bound.
Finally \(H^1(L^2)=0\) by Petri injectivity, and
Riemann--Roch gives
\(b_2\leq2d+1-g-(3c-3)\).
Using \(g=cs+\rho\) and \(d=g+c-1-s\) yields the last equality.
\end{proof}

\begin{remark}
The elementary bound \eqref{eq:specialcoker} may be combined with
Theorem~\ref{thm:maincokernel} just as the cuspidal bound can.
For \(s=1\) it gives \(b_2\leq\rho\); normal generation in this
original-range subcase follows from Ballico--Fontanari \cite{BF}.

The forgetful map
\(\mathcal I^3_{d,r}(C)\to G_d^r(C)\) has fibre
\[
 \{[q]\in\PP\ker\mu_{2,V}:\rk(q)=3\}
\]
over \((L,V)\). Determining the dimension of its image requires
the dimensions of these rank-three loci in the projective kernels.
\end{remark}

\appendix
\section{An explicit Robin rank-drop surface}\label{app:robin}
We study the rank-drop scheme of the following finite-dimensional
Robin evaluation model.

Fix \(N\geq3\) distinct complex numbers \(b_1,\ldots,b_N\) and
\(n\in\CC^*\). For \(\delta=(\delta_1,\ldots,\delta_N)\in\AA^N\),
define
\begin{align}
 \Phi_\delta\colon\CC^N&\longrightarrow\CC^{\binom N2},
 &
 (\Phi_\delta\eta)_{ij}
 &=\delta_i\eta_j+\delta_j\eta_i
    -n\,\frac{\eta_j-\eta_i}{b_i-b_j},\quad i<j,
 \label{eq:Phi}\\
 Z_\delta\colon\Pol_2&\longrightarrow\CC^N,
 &
 (Z_\delta q)_i
 &=\delta_iq(b_i)-\frac n2q'(b_i).
 \label{eq:Z}
\end{align}
Let \(X_\Phi\) be the closed subscheme defined by the
\(N\times N\) minors of \(\Phi_\delta\), and \(X_Z\) the closed
subscheme defined by the \(3\times3\) minors of \(Z_\delta\).

\begin{theorem}\label{thm:robinsurface}
For \(N\geq3\), \(X_\Phi=X_Z\). This scheme is a smooth
irreducible surface, isomorphic to
\[
 \Bl_{\{p_1,\ldots,p_N\}}\PP(\Pol_2)
 \ \setminus\ \bigcup_{i=1}^N\widetilde{\{q(b_i)=0\}},
 \qquad p_i=[(z-b_i)^2].
\]
Here the tilde denotes the strict transform of the indicated line
in the blowup. At every point of this surface, both \(\ker\Phi_\delta\) and
\(\ker Z_\delta\) are one-dimensional.
The part where a kernel vector of \(\Phi_\delta\) has no zero
coordinate is parametrized by
\begin{equation}\label{eq:reciprocal}
 \delta_i=\frac n2\,\frac{q'(b_i)}{q(b_i)},\qquad
 \eta_i=\frac1{q(b_i)}.
\end{equation}
The remaining points form \(N\) affine lines:
\begin{equation}\label{eq:singleton}
 \eta=e_j,\qquad
 \delta_i=\frac n{b_i-b_j}\ (i\ne j),\qquad
 \delta_j\ \text{arbitrary}.
\end{equation}
Here \(e_j\in\CC^N\) is the \(j\)-th standard basis vector.
\end{theorem}

\begin{proof}
\emph{Kernel vectors.}
Suppose \(\Phi_\delta\eta=0\) and \(\eta\ne0\).
If \(\eta_i=0\), a nonzero \(\eta_j\) forces
\(\delta_i=n/(b_i-b_j)\). Two different nonzero coordinates
would give two different values for \(\delta_i\).
Thus a vector with a zero coordinate has singleton support,
and direct substitution gives exactly \eqref{eq:singleton}.

If every \(\eta_i\ne0\), set
\(u_i=\eta_i^{-1}\) and \(v_i=\delta_iu_i/n\).
The pair equations become
\begin{equation}\label{eq:divideddifference}
 \frac{u_i-u_j}{b_i-b_j}=v_i+v_j.
\end{equation}
For any three distinct indices, eliminating their \(u\)'s gives
\[
 (b_i-b_k)v_j=(b_j-b_k)v_i+(b_i-b_j)v_k.
\]
Consequently there is an affine-linear polynomial \(v(z)\)
with \(v(b_i)=v_i\) for every \(i\). Choose \(q\in\Pol_2\)
with \(q'=2v\) and \(q(b_1)=u_1\).
Equation~\eqref{eq:divideddifference} then gives
\(q(b_i)=u_i\) for every \(i\), proving \eqref{eq:reciprocal}.
The converse follows from the exact quadratic identity
\begin{equation}\label{eq:quadraticidentity}
 \frac{q(x)-q(y)}{x-y}=\frac{q'(x)+q'(y)}2.
\end{equation}

A nonzero \(q\in\ker Z_\delta\) vanishing at \(b_j\) also has
\(q'(b_j)=0\), so it is proportional to \((z-b_j)^2\).
Its other equations are exactly \eqref{eq:singleton}.
This proves equality of the two rank-drop sets.
For two elements \(q_1,q_2\in\ker Z_\delta\), the Wronskian
\(q_1q_2'-q_1'q_2\) has degree at most two and vanishes at all
the \(N\geq3\) marked points. It is zero, so \(q_1,q_2\) are
proportional. Hence \(\rk Z_\delta=2\) on the rank-drop set.

Also \(\dim\ker\Phi_\delta=1\) there. If two independent kernel
vectors existed, a nonzero linear combination would have a zero
coordinate and hence singleton support. Two distinct singleton
vectors are impossible, since at a third node they prescribe
different values of \(\delta\). A singleton and a full-support
vector would give a polynomial \(q\) for which
\[
 (z-b_j)q'(z)-2q(z)
\]
vanishes at all \(b_i\), \(i\ne j\). This polynomial has degree
at most one. As there are at least two such nodes, it vanishes
identically, so \(q\) is proportional to \((z-b_j)^2\), contrary
to full support.

\emph{The graph and its blowup.}
Consider the rational map
\[
 \PP(\Pol_2)\dashrightarrow(\PP^1)^N,\qquad
 [q]\longmapsto
 \bigl([\, (n/2)q'(b_i):q(b_i)\,]\bigr)_i.
\]
The \(i\)-th base ideal is generated by the independent linear
forms \(q(b_i),q'(b_i)\), and defines the reduced point \(p_i\).
Near this point all the other maps are regular. The graph of
the remaining pencil is the blowup of its two-generator ideal.
Since the points \(p_i\) are distinct, the complete graph is
the blowup at all of them.
Restrict to the affine target charts where every \(\delta_i\)
is finite. The graph equations become
\[
 \delta_iq(b_i)=\frac n2q'(b_i).
\]
Locally, writing \(u=q(b_i)\), \(v=q'(b_i)\), this is the
blowup chart \((n/2)v=\delta_i u\). It omits the strict
transform of \(u=0\) and retains an affine line of the
exceptional divisor. Thus the graph \(G_Z\) is the displayed
smooth irreducible surface.

On a chart with an invertible \(2\times2\) minor of \(Z_\delta\),
linear elimination recovers its kernel line regularly from
\(\delta\), and the remaining equations are precisely the
\(3\times3\) minors. Since \(Z_\delta\) has rank two at every
rank-drop point, these charts cover. Therefore
\(G_Z\to X_Z\) is a scheme isomorphism.

\emph{Reducedness at the singleton boundary.}
Let
\[
 G_\Phi=\{(\delta,[\eta]):\Phi_\delta\eta=0\}
 \subseteq\AA^N\times\PP^{N-1}.
\]
The formula
\begin{equation}\label{eq:globalkernelmap}
 \eta_i=\prod_{\ell\ne i}q(b_\ell)
\end{equation}
defines a regular map \(G_Z\to G_\Phi\): a polynomial in
\(\ker Z_\delta\) has either no marked root or a double root
at exactly one marked point, so these coordinates never all
vanish. Off the singleton boundary, the inversion leading to
\eqref{eq:divideddifference} identifies \(G_\Phi\) with the
corresponding smooth open subset of \(G_Z\).

At a singleton \(e_j\), normalize \(\eta_j=1\). For \(i\ne j\),
put \(a_i=b_i-b_j\) and \(\varepsilon_i=d\eta_i\); the base
values are \(\delta_i=n/a_i\). For distinct \(i,\ell\ne j\),
linearizing the pair \((i,\ell)\) gives
\[
 \left(\frac n{a_\ell}+\frac n{a_i-a_\ell}\right)
       \varepsilon_i
 +\left(\frac n{a_i}-\frac n{a_i-a_\ell}\right)
       \varepsilon_\ell=0,
\]
or, after multiplying by
\(a_ia_\ell(a_i-a_\ell)/n\),
\[
 a_i^2\varepsilon_i=a_\ell^2\varepsilon_\ell.
\]
These have \(N-2\) independent conditions. Thus
\(\varepsilon_i=\tau/a_i^2\) for one scalar \(\tau\).
The pair \((i,j)\) gives
\[
 d\delta_i
 =-\left(\delta_j+\frac n{a_i}\right)\frac{\tau}{a_i^2}.
\]
The two parameters \(\tau,d\delta_j\) are free. The tangent
space of \(G_\Phi\) therefore has dimension exactly two.
Its underlying space has local dimension two: the graph
parametrization is bijective on geometric points, and the
full-support surface is dense, also at each exceptional line.
Thus each local ring at the boundary has dimension and
embedding dimension two, and is regular.
This proves that \(G_\Phi\) is reduced everywhere.

Finally, on a chart with an invertible \((N-1)\times(N-1)\)
minor of \(\Phi_\delta\), eliminate the normalized kernel
vector. The residual equations are its maximal minors, so
\(G_\Phi\to X_\Phi\) is an isomorphism on that chart.
The corank-one statement shows that these charts cover.
Hence \(X_\Phi\) is reduced. The two reduced closed subschemes
\(X_\Phi,X_Z\subseteq\AA^N\) have the same geometric support,
and therefore the same defining radical ideal.
They are equal, and all the assertions follow.
\end{proof}

\begin{remark}[The two-node exception]\label{rem:twonodes}
When \(N=2\), \(\Phi_\delta\) has one row and a kernel everywhere.
That row is zero exactly at
\[
 \delta_1=\frac n{b_1-b_2},\qquad
 \delta_2=\frac n{b_2-b_1}.
\]
Here \(\dim\ker\Phi_\delta=2\) and \(\dim\ker Z_\delta=2\);
elsewhere both dimensions are one.
The map
\[
 q\longmapsto(q(b_2),q(b_1))
\]
identifies these two kernels. Equation~\eqref{eq:quadraticidentity}
proves that it maps into \(\ker\Phi_\delta\); a polynomial
in its kernel would have two distinct double roots and hence
would be zero. The incidence consequently has a \(\PP^1\)
fibre at the exceptional parameter, whereas its image is all
of \(\AA^2\).
\end{remark}

\subsection*{The three-node determinant}
For \(N=3\), take \((b_1,b_2,b_3)=(0,1,2)\) and
\((\delta_1,\delta_2,\delta_3)=(x,y,z)\).
Using the ordered constant, linear, and quadratic monomials as a
basis of \(\Pol_2\), and indexing the
rows of \(\Phi\) by \((1,2),(1,3),(2,3)\), the two matrices are
\[
 \Phi=
 \begin{pmatrix}
  y-n&x+n&0\\
  z-n/2&0&x+n/2\\
  0&z-n&y+n
 \end{pmatrix},\qquad
 Z=
 \begin{pmatrix}
 x&-n/2&0\\
 y&y-n/2&y-n\\
 z&2z-n/2&4z-2n
 \end{pmatrix}.
\]
Expansion along the first row gives
\begin{align*}
 \det\Phi
 &=-(y-n)(x+n/2)(z-n)
   -(x+n)(z-n/2)(y+n)\\
 &=-2xyz+\frac32nxy-\frac32nyz
       -\frac12n^2x+n^2y-\frac12n^2z,\\
 \det Z
 &=x\bigl((y-n/2)(4z-2n)
              -(y-n)(2z-n/2)\bigr)\\
 &\qquad+\frac n2\bigl(y(4z-2n)-z(y-n)\bigr)\\
 &=2xyz-\frac32nxy+\frac32nyz
       +\frac12n^2x-n^2y+\frac12n^2z.
\end{align*}
Thus
\[
 P=4xyz-3nxy+3nyz+n^2x-2n^2y+n^2z,
 \qquad \det\Phi=-\frac P2,\qquad\det Z=\frac P2.
\]
For this configuration, the common determinantal ideal is \((P)\).

\section{A ramification criterion for dimension bounds}
\label{app:ramification}
The following intersection argument reduces a dimension bound
to maximal rank on a fixed-point ramification locus.

\begin{lemma}\label{lem:ramification}
Let \(C\) be a smooth projective curve, \(p\in C\), and let
\(Z\subseteq\Pic^d(C)\) be a projective integral subvariety on
which \(h^0(C,L)=n\geq1\) is constant. If \(t\geq1\) is an
integer and \(\dim Z\geq t\), then some \(L\in Z\) has
\[
 H^0\bigl(C,L(-(n+t-1)p)\bigr)\ne0.
\]
\end{lemma}

\begin{proof}
Since \(n\geq1\), we have \(d\geq0\). If \(d=0\), every
line bundle in \(Z\) with a section is trivial, contradicting
\(\dim Z\geq t\geq1\). Thus \(d\geq1\).
Let \(\pi\colon C\times Z\to Z\) be the projection. Normalize
a Poincar\'e bundle \(\mathcal P\) on \(C\times Z\) at \(p\),
and put \(\mathcal E=\pi_*\mathcal P\).
Constancy of \(h^0\), together with Riemann--Roch, gives
cohomology and base change, so \(\mathcal E\) is locally free
of rank \(n\). Let
\(p_Y\colon Y=\PP_{\mathrm{lines}}(\mathcal E)\to Z\)
be the projection, and put \(\xi=c_1(\OO_Y(1))\).
A point of \(Y\) is a line bundle
together with a nonzero section up to scalar. Thus \(Y\)
identifies with the inverse image of \(Z\) under the Abel map
\(C^{(d)}\to\Pic^d(C)\). In particular
\(\dim Y=\dim Z+n-1\).

The divisor \(X_p=\{D\in C^{(d)}:p\in D\}\) is ample.
Indeed under the finite surjection \(C^d\to C^{(d)}\), its
line bundle pulls back to
\(\bigotimes_{i=1}^d\operatorname{pr}_i^*\OO_C(p)\), which
is ample; ampleness descends under a finite surjection.
The restriction of its line bundle to \(Y\) is \(\OO_Y(1)\).
Indeed, writing \(\operatorname{pr}_Y\colon C\times Y\to Y\)
for the projection, the universal Abel divisor has line bundle
\[
 (\operatorname{id}_C\times p_Y)^*\mathcal P
 \otimes\operatorname{pr}_Y^*\OO_Y(1).
\]
Restriction to \(p\times Y\), using the normalization of
\(\mathcal P\), gives the asserted identity. This identity
of line bundles holds even when every section in a fiber
vanishes at \(p\).
Consequently \(\xi\) is ample.

Put \(N=n+t-1\). The jet bundle
\(\mathcal J_N=\pi_*(\mathcal P|_{Np\times Z})\) has rank \(N\).
Its filtration by successive powers of the ideal of \(p\)
has trivial line-bundle quotients on \(Z\); each is
\(\mathcal P|_{p\times Z}\) tensored with a fixed
one-dimensional cotangent space. Thus \(c(\mathcal J_N)=1\).
The tautological section line gives an evaluation section of
\(\OO_Y(1)\otimes p_Y^*\mathcal J_N\).
If the lemma were false, this section would be nowhere zero.
Its quotient would then be a vector bundle of rank \(N-1\),
forcing
\[
 0=c_N(\OO_Y(1)\otimes p_Y^*\mathcal J_N)=\xi^N.
\]
But \(\dim Y=\dim Z+n-1\geq N\). Multiplication by
\(\xi^{\dim Y-N}\) would make the positive top self-intersection
of an ample line bundle zero, a contradiction.
\end{proof}

\begin{corollary}\label{cor:ramificationcriterion}
Let \(C\) be a smooth projective curve, and let \(m\geq2\)
be an integer. Let \(W\subseteq\Pic^d(C)\) be a projective
locus, endowed with its reduced structure, on which
\(h^0(L)=n\geq1\) and \(h^0(L^m)\) are constant.
Fix \(p\in C\) and an integer \(t\geq1\).
Suppose that every \(L\in W\) satisfying
\[
 H^0(L(-(n+t-1)p))\ne0
\]
has a maximal-rank degree-\(m\) multiplication map.
Then the locus of non-maximal-rank maps in \(W\) has dimension
at most \(t-1\).
\end{corollary}

\begin{proof}
Constancy of the two section dimensions realizes multiplication
as a morphism of vector bundles. Its non-maximal-rank locus is
closed, hence projective. Apply Lemma~\ref{lem:ramification}
to the reduced structure on any irreducible component of
dimension at least \(t\). The resulting ramified line bundle
contradicts the hypothesis.
\end{proof}

\begin{remark}
The restriction \(n\geq1\) is necessary: a positive-dimensional
subvariety of a negative-degree Picard variety has \(n=0\)
and no section. The corollary reduces the dimension bound to
maximal rank on the fixed-point ramification locus.
\end{remark}

\end{document}